\documentclass[11pt,letterpaper]{article}
\pdftrailerid{\pdfmdfivesum file{\jobname.tex}}
\usepackage[T1]{fontenc}
\usepackage{lmodern,textcomp}
\usepackage[letterpaper,textwidth=6.45in,textheight=8.85in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyvrb}
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Chen's theorem on either side of the midpoint},
  pdfauthor={Wren Aquila},pdfsubject={Prime and almost-prime representations in short intervals}}
\makeatletter
\begingroup
\g@addto@macro\@noligs{\catcode39=13\relax\let'\textquotesingle}
\endgroup
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\eqlink}[1]{\eqref{eq:#1}}
\newcommand{\seclink}[1]{Section~\ref{sec:#1}}
\newcommand{\appcert}{Appendix~\ref{app:cert}}
\newcommand{\pcite}[2]{\href{#1}{#2}}
\title{Chen's theorem on either side of the midpoint}
\author{Wren Aquila}
\date{12 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let \(N=2x\) be a sufficiently large even integer and \(H=x^{0.955285}\).
In each of \((x-H,x)\) and \((x,x+H)\) there are \(\gg H/(\log x)^2\)
primes \(p\) for which \(N-p\) is squarefree with at most two prime factors,
each at least \(x^{0.0937}\). In any prescribed odd class modulo \(2F\),
where \(F\le x^{1/20000}\) is a power of two, the count is
\(\gg H/(F(\log x)^2)\), uniformly in the class, the side and \(F\).
We estimate the signed remainders of the linear sieve on the prime
interval and on the reflected interval of products of three or four
primes. The proof is unconditional. The threshold may be ineffective.
\end{abstract}

\pdfbookmark[1]{Introduction}{intro}
\section*{Introduction}
Chen proved that every sufficiently large even integer \(N\) can be
written as \(p+P_2\), where \(p\) is prime and \(P_2\) has at most two
prime factors counted with multiplicity \cite{chen}. To put the two
summands close together, one restricts the distance of \(p\) from \(N/2\).
We prescribe which summand is larger as well as the class of \(p\)
modulo a growing power of two.

\begin{theorem}\label{thm:centred}
Put \(N=2x\), \(h=0.955285\), \(H=x^h\) and \(a=0.0937\).
Let \(F=2^j\le x^{1/20000}\) with \(j\ge0\), put \(k=2F\), and
fix an odd residue \(B\bmod k\). Choose either \((x-H,x)\) or
\((x,x+H)\) for \(I_p\). Define
\[
 V_N(z)=\prod_{\substack{2<\ell<z\\\ell\ \mathrm{prime},\ \ell\nmid N}}
          \left(1-\frac1{\ell-1}\right),\qquad
 M_a=\frac{H}{F\log x}\,V_N(x^a).
\]
Write \(P^-(u)\) for the least prime factor of \(u\) and \(\Omega(u)\)
for the number of prime factors with multiplicity. As \(N\) tends to
infinity through even integers, the number \(G_2\) of primes
\(p\in I_p\) satisfying
\[
 p\equiv B\pmod k,\qquad \mu^2(N-p)=1,\qquad
 \Omega(N-p)\le2,\qquad P^-(N-p)\ge x^a
\]
satisfies
\[
 G_2\ \ge\ \bigl(0.000004920+o(1)\bigr)M_a .
\]
The error is uniform in \(F,B\) and the choice of side. The threshold
for \(N\) may be Siegel-ineffective.
\end{theorem}

\paragraph{Centred intervals.}
For \(\lvert p-N/2\rvert\le N^\kappa\), Cai and Lu obtained
\(\kappa=0.972\) \cite[Theorem]{cailu}, and Cai obtained \(0.970\)
\cite{cai08}. The definition, the attribution to Cai and a version with
a squarefree complementary summand appear in \cite[(11)--(12) and
Theorem~1.3]{li25}. Theorem~1.7 there allows compatible prescribed
classes for polylogarithmic moduli. At \(\kappa=0.971\), Wu's Theorem~5
gives \(\gg N^\kappa/(\log N)^2\) primes \(p\) with \(\Omega(N-p)\le2\)
in \([\alpha N,\alpha N+N^\kappa]\) for fixed \(0<\alpha<1\)
\cite[pp.~218--219]{wu}. Taking \(\alpha=1/2\) gives the right-hand
interval at the midpoint. The exponent in
Theorem~\ref{thm:centred} is smaller than Cai's by \(0.014715\).

Two earlier exponents require a qualification. Li's Appendix refers to Ross's calculations for \(0.94\) and to the value \(0.98\) in his thesis \cite[Appendix]{liiii}. The thesis gives the interval exponent \(\alpha_1<0.980\) \cite[Theorem~5.1, p.~75]{rossthesis}. Wu and Li cite the journal article \cite{ross} for \(0.98\) \cite[p.~218]{wu}, \cite[(12)]{li25}. Li reports Lou and Yao's exponent \(0.92\) \cite{louyao} and points out that the modulus level in the sieve calculation exceeds the level supplied by their mean-value estimate \cite[Lemma~3.2 and Appendix]{liiii}.

A different restriction measures \(p\) from the origin. Cai obtained
\(p\le N^{0.941}\) \cite{cai15}. Runbo Li obtained the exponent \(0.9409\)
\cite[Theorem~1.4]{li24}, including a squarefree complementary summand
in \cite[Theorem~1.2]{li25}.
A December 2026 preprint by Rivis proposes a proof of the exponent
\(0.93935\) and presents it for specialist verification \cite{rivis}.
A companion paper lowers the small-prime exponent to \(0.915\)
\cite{aquila915}.

\paragraph{Almost-prime twins.}
For the fixed shift \(p+2\), Salerno and Vitolo studied primes in short
intervals for which \(\Omega(p+2)\le2\), obtaining the exponent \(0.9729\) \cite{sv,wu}. Cai and Lu's
Corollary gives the exponent \(0.972\) \cite{cailu}. With
\(C_2=\prod_{\ell>2}(1-(\ell-1)^{-2})\) over primes,
Wu's published Theorem~5 gives at least
\(0.006\cdot2C_2 X^\kappa/(\log X)^2\) such primes in
\([X,X+X^\kappa]\) for \(0.971\le\kappa<1\) and sufficiently
large \(X\) \cite{wu}. A December 2026 preprint by Yu states the exponent \(0.969\) \cite{yuchen}. The exponent \(0.970\) above concerns the
reflected integer \(N-p\). A modulus \(d\) on \(p+2\) would impose
\(p\equiv-2\bmod d\), and switching to \(y=p+2\) would impose
\(y\equiv2\bmod d\) when sifting \(y-2\). The argument here follows
the residue \(N\bmod d\) on both sides of the reflection.

\paragraph{Distribution on the prescribed interval.}
For \(H=x^h\) the classical short-interval modulus scale \(H/\sqrt{x}\)
has exponent \(0.455285\). Perelli, Pintz and Salerno and Timofeev
estimate errors maximised over reduced classes and interval endpoints
\cite{pps,tim}. Timofeev reaches this scale up to logarithms for
\(H\ge x^{3/5+\epsilon}\). Cai and Lu's Lemma~3 and Wu's Lemma~2.4
use the exponent \(h-1/2\). Wu allows an additional convolution factor
of length \(x^{(5h-3)/2-\epsilon}\). His well-factorable estimates in
Lemmas~2.5 and 2.6 concern dyadic bilinear sums of total scale \(X\)
with error \(O_A(X/(\log X)^A)\). The proof of his short-interval
Theorem~5 uses Lemma~2.4 \cite{cailu,wu}. Koukoulopoulos integrates the
error over origins \(y\in[x,2x]\). For \(h\ge5/8\) his Theorem~1.2
allows \(Q^2\le H x^{-(1-h)/3-\epsilon}\), giving exponents below
\(0.470190\) here \cite{kouk}.

For cumulative prime counts in a fixed nonzero residue, Fouvry and
Iwaniec and Bombieri, Friedlander and Iwaniec reached exponents
\(9/17\) and \(4/7\), up to an arbitrarily small loss, with well-factorable
weights \cite[pp.~198--199]{fi}, \cite[Theorem~10]{bfi}. Maynard
obtains \(3/5-\epsilon\) for triply well-factorable weights and also
treats upper linear-sieve weights \cite[Theorems~1.1--1.2]{maynard}.
Lichtman obtains a spectral level beyond \(1/2\), including estimates
uniform in a large residue. His applications count genuine twin primes
and Goldbach representations from above on macroscopic ranges
\cite[Theorems~1.1, 1.2 and 1.7]{lichtman}. Recent bilinear estimates of
Runbo Li use products of two divisor-bounded modulus weights, at a
fixed nonzero residue and specified factor sizes
\cite[Theorem~1.1]{li26a}, \cite[Theorem~1.1]{li26b}.
Yang's convolution estimate also sums over \(lp\le x\) with a
well-factorable modulus weight and an error on the scale
\(x/(\log x)^A\) \cite[(1.1)--(1.2), Theorem~1.4 and its corollary]{yang}.
At two endpoints an error \(O_C(x/(\log x)^C)\) gives the same bound for
the difference, which exceeds \(H/(F(\log x)^A)\) for any fixed \(A,C\)
in the present power range. We have found no short-interval result
supplying this last error at each prescribed origin for the signed lower
and marked upper weights, the residue \(N\), the stride \(2F\), and the
switched levels used below.

\paragraph{Method.}
We give \(N-p\) a weight determined by its prime factors in
\([x^{0.0937},x^{0.2824})\). Two types of triple and one type of
quartet can have positive weight and must be subtracted. By Chen's
switching principle \cite{chen}, we let the product \(y\) of the actual
prime factors run through the reflected interval in each subtraction
and sieve \(N-y\) for primality. This use of a half-weight per marked factor
follows the weighted switching method of Matomäki and Zuniga-Alterman
\cite[Section~7]{mz}. Iwaniec's work on the error in the linear sieve
gives the well-factorability precedent \cite{iwerror}. We factor the
actual supporting moduli, keeping a prescribed mark inside the total level.

The dispersion calculation uses Linnik's method \cite{linnik} in the form
developed for well-factorable weights by Fouvry and Iwaniec
\cite[pp.~198--199]{fi} and by Bombieri, Friedlander and Iwaniec
\cite[Theorem~10]{bfi}. We also use the factorizable-modulus approach of
Zhang and Polymath8a \cite{zhang,polymath}. A second Cauchy inequality pairs frequencies
from the short physical window. A difference along a divisor of the
period is the \(q\)-van der Corput A-process of Heath-Brown and
Graham and Ringrose, in the form developed by Irving
\cite{hbhybrid,gr,irving}. We keep both the short-window Fourier phase
and the common divisors of the paired moduli through the completion.
At full interval length the direct estimate recovers the two relevant
terms of \cite[(5.36)]{polymath}.

The ordinary conductor estimate reaches exponent \(0.455155\) with the
stride included. The unmarked prime sum uses level \(x^{0.471055}\),
and on some splits of the switched products the level reaches
\(x^{0.496494}\). Proposition~\ref{prop:signed} states the signed estimates
proved in Sections~\ref{sec:3} through~\ref{sec:7}, \seclink{8} combines them, and \appcert\ gives the
integer certificate for the levels and the final coefficient.

\section{The signed count}\label{sec:1}

Write \(\log_x u=(\log u)/(\log x)\). A dyad \(n\asymp V\) means an interval with positive endpoints
comparable to \(V\) by absolute constants. Write \(\mathcal L=\log x,\ f=0.000050,\
h_0=h-f=0.955235,\ \tau=1-h=0.044715,\ \theta=h_0-0.500080=0.455155,\ b=0.282400,\ D_0=0.471055\).
In \(x^d,x^{D_0},x^{D(t)}\) the superscripts are sieve level exponents. As a divisor index, \(d\)
denotes an integer. All positive-power slack below is independent of \(N,k,B\). Write \(I=N-I_p\).
The eligible primes are the odd primes \(\ell\nmid N\). For any \(z\), let \(S_z(v)\) indicate that
no eligible \(\ell<z\) divides \(v\). On a genuine original site \(p\) near \(x\), \(u=N-p\) is odd
and coprime to \(N\). Indeed if \(p\mid N\), the integer \(N/p=2+O(H/x)\) must equal 2, and the
intervals omit \(p=x\). On these sites \(S_z(u)\) is full roughness. On auxiliary integers it is
precisely the \emph{eligible-prime} indicator. The upper and lower Rosser inequalities below use
this latter meaning everywhere, including on \(u/q\) after a mark.

On all rough \(u\) define the weight
\[
       W(u)=1-\tfrac12\sum_{\substack{x^a\le q<x^b\\ q\mid u,\ q\ {\rm prime}}}1 .
\]
For each odd prime \(q\ge x^a\), at most \(H/(kq^2)+1\) sites have \(q^2\mid u\). Their sum is
\(O((H/k)x^{-a}+\sqrt x)\), so removing nonsquarefree rough sites from the weighted count costs
\(o(M_a)\). Here \(M_a\gg H/(F\mathcal L^2)\) by the Euler product in \seclink{8}. For sufficiently
large \(x\), \(\Omega(u)\le\log(2x)/(a\log x)\le2/a\). Thus \(|W(u)|\le1+1/a\). Every good \(u\) has
weight at most one. For bad \(u\) positive weight occurs only with zero or one mark. Without a mark
only a triple is possible, since \(4b>1\). With one mark a triple or quartet is possible, and five
factors exceed the available exponent since \(a+4b>1\). Their respective weights are
\(1,\tfrac12,\tfrac12\). More explicitly, let \(S\) count the original rough prime sites, \(S_q\)
the rough sites with \(q\mid u\) in the marked band, and \(B_{j,i}\) the squarefree rough sites with
exactly \(j\) factors and \(i\) marks. If \(G_2\) denotes the count in the theorem, then
\[
 G_2\ \ge\ S-\tfrac12\sum_q S_q
      -B_{3,0}-\tfrac12B_{3,1}-\tfrac12B_{4,1}
      -2(1+1/a)\big((H/k)x^{-a}+\sqrt x\big).
\]
Apply the lower sieve to the positive \(S\) and upper sieves to every debit. The one-mark quartets
enter because \(a+3b=0.9409\), outside the hypothesis \(\alpha+3\beta>1\) in Cai--Lu's Lemma 5. For
an example of this configuration take \(N=199582=99793+3\cdot29\cdot31\cdot37\). The first summand
is prime by trial division through 315, and only 3 is marked at \(x=99791\)~\cite[Lemma~5]{cailu},
\cite[Section~7]{mz}.

In the original sieve the physical sequence is \(y=p\in I_p,\ y=B\bmod k\), and a divisor of the
opposite imposes \(y=N\bmod d\). A marked prime \(q\ge x^a\) is eligible on every such site and
outside the primes sifted up to \(x^a\). Count \(q\mid N-y\) and apply the upper polynomial to the
remaining eligible-prime condition on \((N-y)/q\). In each bad sector switch to \(y\in I\), the
product of actual primes of the indicated sizes, in the class \(N-B\bmod k\). An eligible divisor of
\(N-y\) again imposes \(y=N\bmod d\). Every genuine prime \(N-y\) exceeds the switched sifting
limit. The nonnegative upper polynomial therefore majorizes its indicator on each such product.
Allowing extra products with a factor dividing \(N\), or on the boundary where two factor sizes
meet, is legitimate in an \emph{upper} count. Use one increasing order of the prime factors.

\section{The signed Rosser remainders}\label{sec:2}

Let \(z\) be the sifting limit. Use the usual dimension-one upper/lower Rosser polynomials
\(U,L_-\), with coefficients \(\mu(d)\) on their respective supports. They give \(L_-\le S_z\le U\)
pointwise. For decreasing primes \(p_1>\cdots>p_j\) the upper support tests \(p_1\cdots
p_{i-1}p_i^3<x^D\) at odd \(i\) and the lower at even \(i\). In the original lower polynomial
\(p_1<x^a\) gives the initial square test \(p_1^2<x^{D_0}\). The principal local probability is
\(g(\ell)=1/(\ell-1)\) at eligible primes, zero elsewhere. Write
\(V_N(z)=\prod_{\ell<z}(1-g(\ell))\). The dimension bound
\[
 V_N(w)/V_N(z)\le(\log z/\log w)(1+C/\log w),\qquad 2\le w\le z,
\]
holds with an absolute \(C\), by the Mertens estimates for all odd primes (deleting factors only
decreases the ratio). Iwaniec's model bounds give \(V_N(z)(f_1(s)-o(1))\) below and
\(V_N(z)(F_1(s)+o(1))\) above, \(s=\log(x^D)/\log z\). They apply to the expectations of these
polynomials. Expanding each polynomial leaves its actual signed remainder, which
Sections~\ref{sec:3} through~\ref{sec:7} estimate. With \(E_*=2e^\gamma\), \(sF_1(s)=E_*\) for
\(1\le s\le3\), \(f_1(s)=0\) through 2, then \((sf_1(s))'=F_1(s-1)\) and \((sF_1(s))'=f_1(s-1)\) on
the respective continuation ranges~\cite[Theorem~1, (3.1)--(3.6) and Section~4]{iwaniec},
\cite[Lemmas~1--2]{cailu}.

For an original prime let \(Y=\int_{I_p}dy/\log y\). For a rectangular box of labelled prime factors
let \(Y=\int_{\prod u_i\in I}\prod du_i/\log u_i\) with the individual size cutoffs. \seclink{6}
covers the sorted sector by such boxes. Smooth versions carry the same weights in the integrals. In
either case write \(C\) for the appropriate odd class modulo \(k\). The model for any squarefree
modulus \(d\) made of eligible primes, including a possible mark, is \(Y/(F\varphi(d))\), since
\(\varphi(k)=F\). For a physical sequence of weight \(\alpha(y)\), write
\(A_d=\sum_y\alpha(y)1_{y=C\bmod k}1_{y=N\bmod d}\).

\begin{proposition}[Signed sieve remainders]\label{prop:signed}
Use the unmarked lower polynomial on the primes, the upper polynomial
with a designated mark on the primes, or the upper polynomial on a box
of switched prime products. Take the respective levels and sifting
limits of Sections~\ref{sec:6} and~\ref{sec:7}. For their signed
coefficients \(\lambda_d\) and each fixed \(A>0\), uniformly in the
parameters of Theorem~\ref{thm:centred}, one has
\[
       \left|\sum_d\lambda_d\left(A_d-\frac{Y}{F\varphi(d)}\right)\right|
              \ll_A \frac{H}{F\mathcal L^A}.
\]
\end{proposition}
In a marked band, \(d\) includes the prime mark and its choices are summed inside the coefficient.
The enlarged smooth boxes used for an upper count have their own principal integrals.

For an eligible prime \(l\) put
\[
 G_l(y)=1_{y=N\bmod l}-1_{(y,l)=1}/(l-1),\qquad G_e=\prod_{l\mid e}G_l .
\]
Expand \(1_{y=N\bmod d}\) with the two summands \(G_l(y)\) and \(1_{(y,l)=1}/(l-1)\). Fix the
omitted cofactor \(c=d/e\), retaining its weight \(1/\varphi(c)\) and condition \((y,c)=1\). For
\(e=1\) the principal mass above results. For \(1<e\le x^\theta\) the total error is proved next,
before any high-conductor factorization of \(e\). For \(e>x^\theta\) keep \(G_e\) intact through the
choice of the physical split. The original signed coefficient depends on \(ce\), and is bounded
absolutely by a constant because a marked modulus permits at most \(1/a+1\) choices of mark.
Restrictions on its prime divisors or on the marked band may be retained. The reciprocal cofactor
sums absorb uniform ordinary errors. Indeed for fixed \(s\ge0\) the squarefree sum \(\sum_{c\le
x}\mu^2(c)\tau(c)^s/\varphi(c)\) is at most \(\prod_{p\le x}(1+2^s/(p-1))\ll_s\mathcal L^{O_s(1)}\)
by Mertens.

\section{Ordinary conductors and the power-of-two stride}\label{sec:3}

\subsection{Small conductors}

First take \(e\le\mathcal L^{B_1}\), with \(B_1\) fixed as large as needed. All genuine prime
factors in a switched tuple are \(\gg x^a\), including the boundary enlargement in \seclink{6}.
Removing the condition \((y,c)=1\) from counts on this range changes the sum for fixed \(c\) by at
most \(\mathcal L^{O(B_1+1)}((H/k)x^{-a}+1)\). Indeed each offending prime divisor \(p\mid c\) is
\(\gg x^a\), each congruence \(p\mid y,\ y=C\bmod k\) has at most \(H/(kp)+1\) solutions, and each
integer has bounded multiplicity as an ordered product of a fixed number of primes. The same
argument includes the original prime. For \(t\mid e\), expand \(G_e\) into the classes modulo \(t\)
with coefficients \(\mu(e/t)/\varphi(e/t)\). The unretained primes of \(e\) are automatically units
at these sites.

We need the prime theorem in each class modulo \(kt\). Lift the two-part by a power of two
\(m\in[x^{0.001},2x^{0.001})\). For \(Q=mkt\), \(\log Q\asymp\mathcal L,\ \operatorname{rad}(Q)\le
2\mathcal L^{B_1}\). A real primitive conductor dividing \(Q\) divides \(8t\). Siegel's bound, with
its exponent chosen after \(B_1\), gives \(1-\beta\gg_{B_1}\mathcal L^{-1/2}\) for a possible real
zero. It excludes the exceptional strip of width \(1/(13\log(3Q))\) for sufficiently large \(x\). In
Thorner--Zaman's (3.1) and Corollary 3.1 the nonexceptional length exponent is \(7/12\). The radical
contributes \(O_{B_1}(\log\mathcal L)\), and the error is smaller than any power of \(1/\mathcal L\)
when the length condition has fixed power slack at a height \(X=x^{u+o(1)}\), \(u\ge1/4-o(1)\). More
explicitly their exponential denominator is \(O_{B_1}(\log\mathcal L+(\mathcal L\log\mathcal
L)^{3/4}+(\mathcal L\log\mathcal L)^{3/7})\) here. Summing the \(m\) lifts of a reduced class
restores the denominator \(F\varphi(t)\). This is the sole potentially ineffective
step~\cite[Theorem~1.1, (3.1) and Corollary~3.1]{tz}, \cite[Chapter~21]{davenport}.

For a switched tuple fix all factors except one of largest dyadic size, and write \(P\) for their
product. The remaining prime lies at height \(X\asymp x/P\), with \(X\ge x^{1/4-o(1)}\), in a length
\(\asymp H/P\). Its class modulo \(kt\) is reduced since all factors are odd and exceed \(t\). The
ratio of \((H/P)/\varphi(Q)\) to \(X^{7/12}\) is at least \(x^{(5/12)(1/4)-\tau-f-0.001-o(1)}\),
which exceeds \(x^{0.0583}\) for sufficiently large \(x\). Thus the length condition holds with, for
example, \(X^{7/12+0.05}\). For an intersection \((s_1,s_2]\) of length at most \(O(H/P)\), take
\(s_0=s_1-H/P\). Subtract the two prime counts on \((s_0,s_2]\) and \((s_0,s_1]\), whose lengths
each meet the corollary's requirement. This treats even an arbitrarily short intersection.
Subtraction and partial summation give the prime \emph{measure} \(du/\log u\) on the subinterval
with absolute error \(O_A((H/P)/(F\varphi(t)\mathcal L^A))\), also for bounded weights of
polylogarithmic variation after increasing \(A\). The original prime has \(P=1\). Summing \(1/P\)
over the frozen tuple costs at most a power of \(\mathcal L\).

To obtain the continuous main term for the other factors, change the last variable to \(y=P u\),
giving \(dy/(P\log(y/P))\). At fixed \(y\) and other coordinates replace each remaining prime sum by
its integral, by the ordinary prime number theorem with arbitrary log saving on a dyad and partial
summation with the reciprocal weight. An interval cutoff becomes an interval in that factor. For a
dyad \(u\asymp P'\gg x^a\), the remaining weight in \(u\), including \(1/u\), has supremum plus
total variation \(\ll\mathcal L^C/P'\) with the other reciprocal factors taken outside. The ordinary
prime theorem has dyadic cumulative error \(O_A(P'\mathcal L^{-A-C})\). After the other reciprocal
sums and the \(y\)-integration, the error is \(O_A(H/(F\varphi(t)\mathcal L^A))\). This proves the
asserted mass for \(e=1\). For \(e>1\) the masses cancel since \(\sum_{t\mid e}\mu(e/t)=0\).

\subsection{The hybrid large sieve}

For \(\mathcal L^{B_1}<e\asymp Q\le x^\theta\) use
\[
 G_e(y)=\frac{1}{\varphi(e)}\sum_{\chi\bmod e}^{*}\bar\chi(N)\chi(y).
\]
At one prime this is character orthogonality with the principal character removed. Multiplication
proves the identity for squarefree \(e\), including on nonunits. The character expansion of the
class modulo \(k\) has coefficient \(1/F\). Fix the primitive two-part \(M\mid k\) of the latter
character. Restrictions \((y,2c)=1\) split on physical factors. Reduced fractions of denominators
\(Me\), \(e\asymp Q\), have spacing at least \(1/(4MQ^2)\) because their cross differences have
numerator a multiple of \(M\). At each modulus \(m=Me\), Gauss expansion and character orthogonality
bound the sum of primitive character squares by \((\varphi(m)/m)\sum_{a\bmod m}^{*}|\sum_n a_n
e(an/m)|^2\), where \(e(t)=\exp(2\pi it)\). Summing the distinct fractions and using the additive
large sieve of Montgomery and Vaughan gives a mean square of at most \(O(P+MQ^2)\sum|a_n|^2\) for
coefficients on an interval of length \(P\). For \(|t|\le Z'\), \(Z'\ge1\), the cost on a dyad of
length \(P\) is \(O(P+MQ^2Z')\sum|a_n|^2\). Indeed a log-interval indicator of width \(c_0/Z'\) has
Fourier transform \(\gg 1/Z'\) on those heights, so Plancherel bounds the mean square by an integral
of short squares times \(O((Z')^2)\). Each interval contains \(O(1+P/Z')\) consecutive sites and
each site occurs on log-length \(O(1/Z')\)~\cite[Theorem~1]{mv}.

On the line \(\Re s=1\), take two physical groups of lengths \(P_1P_2\asymp x\), each with squared
coefficient norm \(\ll\mathcal L^C/P_i\) by the divisor moment bounds. For example a fixed
convolution divisor function \(\tau_r\) satisfies \(\tau_r^2\le\tau_{r^2}\) and \(\sum_{n\le
Y}\tau_j(n)\le Y(1+\log Y)^{j-1}\). All group orders are fixed. For a physical interval of length
\(O(H)\) the difference of its Perron kernels is \(O(H\min(1,T/Z'))\) at a height band \(Z'\),
\(T=x/H\). With half-integer endpoints and truncation at \(x^8\), the half-unit distance from any
integer gives a negligible error by the truncated Perron inequality and divisor bounds. Divide the
band estimate by \(H/(F\varphi(c))\). Using \(1/\varphi(e)\ll\mathcal L/Q\), Cauchy on the two
groups gives at most \((\mathcal L^C/Q)\min(1,T/Z')\prod_{i=1}^2(1+MQ^2Z'/P_i)^{1/2}\). The sum over
the \(O(\log x)\) height bands is
\begin{equation}\label{eq:1}
 \ll \mathcal L^C\left\{Q^{-1}+
       \sqrt{kT/\min(P_1,P_2)}+kQT/\sqrt x\right\}.
\end{equation}
At \(Z'>T\) the factor \(T/Z'\) pays the extra height. Smooth physical weights follow by partial
summation. For true switched products one may put any one prime in the first group and the rest in
the second, giving both groups exponents at least \(a-o(1)>\tau+f=0.044765\). Also
\(f+\theta+\tau=0.499920<1/2\).

\subsection{The original prime}

For the original prime put \(U_1=V_1=x^{0.14}\) in Vaughan's identity
\[
 \Lambda=\Lambda_{\le U_1}+\mu_{\le V_1}*\log
     -\Lambda_{\le U_1}*\mu_{\le V_1}*\mathbf1
     +\Lambda_{> U_1}*\mu_{> V_1}*\mathbf1.
\]

Its short convolution with a free or logarithmic interval, when the grouped variable is at most
\(x^{0.14}\), costs \(\ll x^{0.14}(MQ)^{3/2}\mathcal L^C/(F\varphi(c))\) after summing the
\(O(MQ^2)\) characters with their weights. The remaining interval has character sum
\(O(\sqrt{Me}\log(2Me))\) by Pólya--Vinogradov. Indeed the primitive character modulo \(Me>1\) has
Fourier coefficients of size at most \(1/\sqrt{Me}\) after normalisation and zero coefficient at
frequency zero. Summing the geometric interval transform over nonzero frequencies costs
\(O(Me\log(2Me))\). Partial summation supplies the log-weighted form. The coprimality at \(2c\) can
be expanded by divisors. Their extra factor \(\tau(2c)\) costs log powers on summation with
\(1/\varphi(c)\). The inequality \(0.14+1.5(f+\theta)=0.8228075<h\) suffices. In the rest of the
short convolution the grouped length is between \(x^{0.14}\) and \(x^{0.28}\). Both groups in the
long convolution are at least \(x^{0.14-o(1)}\). Formula \eqlink{1} applies. The isolated
\(\Lambda_{\le x^{0.14}}\) misses the interval. Dividing by \(\log y\) is harmless on this dyad, and
the proper powers can be removed as in \seclink{6}. The \(O(\log x)\) choices of \(M\), the
reciprocal cofactor sums and the dyads cost only log powers, with exponents independent of \(B_1\)
in \eqlink{1}. Choose \(B_1\) large compared with those powers and the desired saving, then request
the corresponding log accuracy in the small-conductor prime theorem~\cite[Chapter~3]{vaughan},
\cite[Chapter~23]{davenport}.

\section{The first square on the physical interval}\label{sec:4}

For \(e>x^\theta\), \seclink{6} reduces the signed sieve remainder to the dyadic sum in \eqlink{2}.
Write \(X\asymp x\) for the initial centre of the physical interval (it can decrease after the
division in \seclink{6}), \(H'\) for its window length, \(UV\asymp X\), \(r\asymp R,\ s\asymp S\).
The odd squarefree \(r,s\) are coprime to each other, to \(k\), and to the numerator of the target
\(A_0\) imposed at odd primes. Initially \(A_0=N\). The computation allows the same rational unit
target at all retained odd primes, with invertible denominator. Write \(b_r\) for the joint class
\(C\bmod k,A_0\bmod r\), and use \(A_0\) as target in \(G_s\). Define
\begin{equation}\label{eq:2}
 \begin{split}
 \mathcal E &=\sum_{r,s}\lambda_{r,s}\sum_{m,n}a_m b_n\,w(mn)
           1_{mn=b_r\bmod kr}G_s(mn),\\
 K&=\frac{H' V}{X kR},\quad Z=\frac{kRS^2 V}{H'},\quad
 J=\frac Vk,\quad T=\frac X{H'} .
 \end{split}
\end{equation}
The coefficients \(a_m,b_n\) are supported on \(m\asymp U,n\asymp V\), respectively. The three
coefficients may have fixed divisor-power and log growth. In particular \(\lambda_{r,s}\) may depend
jointly on \(r,s\). The support of \(w\) lies within \(O(H')\) of \(X\), with derivatives
\(\ll_i(\mathcal L^C/H')^i\). We use \(K,S,V/(kS),H'/(kRS^2)\) all greater than fixed powers of
\(x\). Harmless dyadic constants are allowed in these comparisons. Estimates in this and the next
section have a factor \(O_\epsilon(x^\epsilon)\) for every fixed \(\epsilon>0\), with Mellin and
Fourier truncation exponents chosen sufficiently small in terms of it. Proposition~\ref{prop:disp}
at the end of \seclink{5} collects the bounds for this sum.

\subsection{The first square and its two diagonals}

In the calculation write \(H_*=H'\), \(\alpha_m=a_m\),
\(\beta_n=b_n\), \(\xi=A_0\) and \(W_0=kr\). The letters \(L,\nu,c\)
will denote the bin parameter, the number of moving terminals and the
common divisor of the two terminals, respectively. Write
\(e(t)=\exp(2\pi i t)\) and \(e_d(t)=e(t/d)\). The numerator and
denominator of \(\xi\) are units at the odd sieve primes. At a prime \(p\)
the local factor is
\[
 G_p(y)=1_{y=\xi\bmod p}-1_{p\nmid y}/(p-1),\qquad G_s=\prod_{p\mid s}G_p .
\]
We use \(\ll_\epsilon x^\epsilon\) for fixed divisor powers, log powers and smooth truncation
losses. Only finitely many such losses occur. Given the final \(\epsilon\), choose the individual
divisor exponents and the Fourier and Mellin cutoffs small enough for their sum. All scales in a
nonempty sum are \(x^{O(1)}\).

For fixed \(r\) let \(D_m=\sum_{s,n}\lambda_{r,s}\beta_n w(mn)1_{mn=b_r\bmod W_0}G_s(mn)\). Cauchy
first in \(r\) and then in \(m\) gives
\[
 |{\cal E}|^2\ll_\epsilon RU x^\epsilon
             \sum_{r\asymp R}\sum_m \psi(m/U)|D_m|^2 .
\]
Here \(\psi\ge0\) is a smooth compact dyadic majorant equal to one on the original \(m\)-support.
This uses \(\sum_{m\asymp U}|\alpha_m|^2\ll_\epsilon U x^\epsilon\). There is just one \(r\) in each
square. In its expansion the two coefficients are \(\lambda_{r,s_1}\overline{\lambda_{r,s_2}}\).
Their arguments in \(s\) need no factorization.

Since \(b_r\) is a unit, both congruences imply \((n,W_0)=1\), \(n'=n+W_0 l\), \(m=b_r\bar n\bmod
W_0\). Conversely these conditions give both congruences. From \(|m(n'-n)|\ll H_*\) and \(m\asymp
U\asymp X/V\) we get \(|l|\ll K\). Insert smooth functions of \(n/V,n'/V\) equal to one on the
supports, so both variables stay on positive dyads in later integrations.

\emph{At \(l=0\)} the two \(\beta\)'s yield \(|\beta_n|^2\). At fixed \(y=mn\) the squared sum over
\(s\) is nonnegative. The total outside weight over its factorizations is
\(O_\epsilon(x^\epsilon)\). The remaining upper bound is a constant times
\[
 x^\epsilon\!\!\!\sum_{\substack{|y-X|\ll H_*\\y=b_r\bmod W_0}}
                  \left|\sum_s\lambda_{r,s}G_s(y)\right|^2 .
\]
For each pair \(s_1,s_2\), expand the point masses and \(1_{p\nmid y}=1-1_{p\mid y}\) prime by
prime. Each resulting progression is coprime in modulus to \(W_0\), or empty by incompatibility. Its
count differs from length times its density by \(O(1)\), and the sum of absolute coefficients is
\(O(1)^{\omega(s_1s_2)}\). The mean at a prime unique to one terminal is zero. On an equal pair the
local mean of \(G_p^2\) is \((p-2)/(p(p-1))\le1/p\). Thus the means cost \(\ll_\epsilon x^\epsilon
H_*/W_0\), since \(\sum_{s\asymp S}1/s\ll1\). All endpoint errors cost \(\ll_\epsilon x^\epsilon
S^2\), absorbed by \(H_*/W_0\) by the fourth domain assumption.

\emph{At \(s_1=s_2=s,\ l\ne0\)} majorize each factor by \(\sum_{d\mid s}1_{y=\xi\bmod
d}/\varphi(s/d)\). For a fixed \(m\) contributing to the original sum we have \((m,W_0s)=1\). The
absolute single \(n\)-sum in its \(W_0\)-class and physical window is
\[
 \ll \sum_{d\mid s}\frac{1+H_*/(m W_0d)}{\varphi(s/d)}
 \ll_\epsilon x^\epsilon(1+K/S).
\]
Summing that same single sum over \(m\) by \(y=mn\) costs
\(\ll_\epsilon x^\epsilon(1+H_*/(W_0s))\) for this \(s\). These two bounds control the double
\(n,n'\)-sum by the supremum of one factor times the total mass of the other. Summation over \(s\)
gives \(\ll_\epsilon x^\epsilon(H_*/W_0)(1+K/S)\), since \(H_*/W_0\gg S^2\). Including \(l=0\) in
this positive majorant only enlarges it. Multiplying the diagonal bounds by \(RU\), summing \(O(R)\)
outer moduli, and dividing by \((H_*/k)^2\) costs \(\ll_\epsilon x^\epsilon(K^{-1}+S^{-1})\), since
\(kRU/H_*\asymp K^{-1}\).

\subsection{Poisson summation at two different terminals}

Fix \(r\) and \(l\ne0\), and write \(c=(s_1,s_2),\ s_1=ca_1,\ s_2=ca_2,\ W=S/c\). Squarefreeness
gives pairwise coprimality of \(c,a_1,a_2\), also coprime to \(kr\). The unequal terminals ensure
\(a_1a_2>1\). Each \(a_i\asymp W\). Put \(D'=W_0 c a_1a_2\), and write \(w(y)=\omega((y-X)/H_*)\).
For fixed \(n,n'=n+W_0l\) use Poisson on each residue modulo \(D'\). The finite transform has the
\emph{positive} character \(e_{D'}(jt)\). Its continuous partner is \(D'^{-1}\int
f(m)e(-jm/D')\,dm\). Substituting \(m=(X+H_*t)/n\) gives exactly
\[
 \frac{H_*}{nD'}\, e\!\left(-\frac{jX}{nD'}\right)
 \int\psi\!\left(\frac{X+H_*t}{nU}\right)\omega(t)
 \overline{\omega\!\left(t+(X/H_*+t)W_0l/n\right)}
                 e\!\left(-\frac{jH_*t}{nD'}\right)\,dt .
\]
The prefactor \(H_*/(nD')\asymp c/Z\). Divide it by \(c/Z\) and include the resulting bounded smooth
ratio and both dyadic cutoffs in an amplitude \(A_\gamma(n)\), where the record is
\(\gamma=(a_1,a_2,j)\). Thus the continuous factor is
\begin{equation}\label{eq:3}
 (c/Z)e(-jX/(nD')) A_\gamma(n),\qquad
       0<|j|\le B_0=(Z/c)x^\eta .
\end{equation}
Here the zero frequency will vanish. On the support \((X/H_*)|W_0l|/V\ll1\), so differentiating
either window in \(n/V\) has only log-power cost. Integration by parts \(d\) times in \(t\) bounds
the untruncated integral by \(\ll_d(\log x)^{O_d(1)}(1+|j|c/Z)^{-d}\). Summing its tail and the
polynomially many original records and sites gives \(O(x^{-C})\) for any prescribed \(C\) by
choosing \(d\) after \(\eta\). On retained records, \(i\) derivatives in \(n/V\) cost
\(x^{O_i(\eta)}(\log x)^{O_i(1)}\), from \(|j|H_*/(nD')\ll x^\eta\). If \(B_0<1\) the retained sum
is empty.

The sign of the continuous phase can also be seen with
\(\psi=1\) and \(\omega(t)=\exp(-\pi t^2)\). Put
\(\mathcal Q=n^2+n'^2\) and \(m_*=X(n+n')/\mathcal Q\).
Completing the square in the original \(m\)-integral gives, after division by \(D'\),
\[
 \frac{H_*}{D'\sqrt{\mathcal Q}}
 \exp\!\left(-\frac{\pi X^2(n-n')^2}{\mathcal Q H_*^2}
             -\frac{\pi H_*^2j^2}{\mathcal Q D'^2}\right)e(-jm_*/D').
\]
Extracting the phase in \eqlink{3} leaves \(e(-j(m_*-X/n)/D')\) inside the amplitude.

Here is the finite factor before normalisation. On a complete \(m\)-period write it as
\[
 \sum_{z\bmod D'}1_{z=b_r\bar n\bmod W_0}\,
 G_{s_1}(zn)G_{s_2}(zn')e_{D'}(jz),\qquad(n,W_0)=1.
\]
The Chinese remainder theorem splits its additive character at each prime \(p\mid ca_1a_2\) with
multiplier \(j\overline{D'/p}\bmod p\). At \(W_0\) the prescribed class contributes
\(e_{W_0}(jb_r\overline{nc a_1a_2})\). At \(p\) unique to \(a_i\), write \(n_i=n,n'\) respectively.
A nonunit \(n_i\) makes \(G_p(zn_i)\) identically zero. For a unit, summing
\(1_{z=\xi/n_i}-1_{z\ne0}/(p-1)\) gives zero for \(p\mid j\). For \(p\nmid j\) it gives
\[
 e_p(j\xi\,\overline{n_i(D'/p)})+1/(p-1).
\]
In particular \(j=0\) vanishes for unequal terminals. At \(p\mid c\) a nonunit in either slot again
gives zero. On two units let \(u_i=\xi/n_i\bmod p\) and \(t_p=j\overline{D'/p}\). Expansion gives
the exact sum
\[
 1_{u_1=u_2}e_p(t_pu_1)
 -\frac{e_p(t_pu_1)+e_p(t_pu_2)}{p-1}
 +\frac{\sum_{z\ne0}e_p(t_pz)}{(p-1)^2}.
\]
Since \(p\nmid W_0\), the equality of roots is equivalent to \(p\mid l\). This costs \(O(1)\) in
that case and \(O(1/p)\) otherwise, including \(p\mid j\). The product at \(c\) has modulus
\(\ll_\epsilon x^\epsilon(c,l)/c\).

Write \(n=n_0+kc\,t\) on each class modulo \(kc\). Its length is \(O(J_c)\), \(J_c=V/(kc)=J/c\gg1\),
since \(c\ll S\) and \(J/S\) has a fixed power surplus. Classes containing a nonunit at \(k\)
vanish. The \(k\)-part of the \(W_0\) factor and all factors at \(c\) are constant in \(t\) at fixed
record. Extract \((c,l)/c\), leaving these complex factors and
\(\lambda_{r,ca_1}\overline{\lambda_{r,ca_2}}\) as a scalar of modulus \(\ll_\epsilon x^\epsilon\).
Let \(F_\gamma(t)\) be the remaining periodic product over \(ra_1a_2\), with its unit indicators. It
has supremum \(\ll_\epsilon x^\epsilon\). At every one of its primes the map \(t\mapsto n_0+kc\,t\)
is invertible. The amplitude and the unnormalised exponential in the physical variable still depend
on the record.

\section{Pairing frequencies and completing the progression}\label{sec:5}

\subsection{The second Cauchy inequality and its determinant count}

Fix \(r,l,c,n_0\). Choose \(\nu=1\) or \(2\). For \(\nu=1\), also fix \(a_2=b_f\) and let
\(\Pi=a_1\) move. For \(\nu=2\) put \(b_f=1,\ \Pi=a_1a_2\), allowing both ordered factors to move.
Then \(D'=W_0c b_f\Pi\). Put \(D_*=B_0 W^\nu\). The family has at most \(O_\epsilon(x^\epsilon
D_*)\) records. This is an upper reference mass and applies to arbitrary subsets with zero
coefficients. Let \(L\ge1\) denote the bin parameter in this proof. All signed \(j/\Pi\) lie in an
interval of length \(O(B_0/W^\nu)\). Subdivide it into \(O(L)\) intervals of width at most \(C
B_0/(LW^\nu)\), assigning endpoints once.

Write \(h_\gamma\) for the bounded scalar above and
\[
 z_\gamma(t)=h_\gamma F_\gamma(t) A_\gamma(n)
                 e\!\left(-\frac{Xj}{W_0c b_f\Pi n}\right),\qquad
 S_h(t)=\sum_{\gamma:\, j/\Pi\ \mathrm{in\ bin}\ h}z_\gamma(t).
\]
Let \(w_0\) be a smooth majorant of the dyad in \(n\). For the arbitrary physical coefficient, the
square of the normalised sum is at most
\[
 \begin{split}
 \left|\frac{\sum_t\beta_n\overline{\beta_{n'}}\sum_h S_h(t)}
                  {J_cD_*}\right|^2
 &\ll_\epsilon x^\epsilon\frac{L}{J_cD_*^2}\sum_t w_0(n)\sum_h |S_h(t)|^2\\
 &\ll_\epsilon x^\epsilon\frac{L}{D_*^2}
       \sum_{\gamma,\gamma'\ \mathrm{in\ same\ bin}} |I_{\gamma,\gamma'}|.
 \end{split}
\]
The first inequality uses \(\sum_{t:\,n\asymp V}|\beta_n\overline{\beta_{n'}}|^2\ll_\epsilon
J_cx^\epsilon\) and \(|\sum_h S_h|^2\le O(L)\sum_h|S_h|^2\). In the second, expand the square,
remove the scalar factors, and set
\[
 I_{\gamma,\gamma'}=\frac1{J_c}\sum_t F_\gamma(t)\overline{F_{\gamma'}(t)}
              W_{\gamma,\gamma'}(t)e(\alpha/n),\qquad
 \alpha=-\frac{X}{W_0c b_f}\left(\frac j\Pi-\frac{i}{\Pi'}\right).
\]
The new weight is \(w_0 A_\gamma\overline{A_{\gamma'}}\), with the same scaled derivative bounds. In
particular all translates taken below act on smooth archimedean factors and finite periodic
functions. The same-bin restriction gives
\[
 |\alpha|/V\ll \frac{XB_0}{LW_0c\,b_f W^\nu V}
       \ll Tx^\eta/L,
\]
since \(b_f W^\nu\asymp W^2,\ W_0c W^2\asymp kRS^2/c\). A single record without binning has
\(|Xj/(D'V)|\ll Tx^\eta\). These bounds account for the physical length \(H_*\) in the curved phase.

Write \(g=(\Pi,\Pi'),\ \Delta=j\Pi'-i\Pi\). Both signed integers \(j\Pi',i\Pi\) are nonzero, of size
\(O(D_*)\). At \(\Delta=0\), choose their common signed value, then factor it in both ways. Each
factorization, including splitting either \(\Pi\) into two labelled terminals, has
\(O_\epsilon(x^\epsilon)\) choices, so there are \(O_\epsilon(x^\epsilon D_*)\) ordered pairs. The
bound \(|I|\ll_\epsilon x^\epsilon\) gives a cost \(O_\epsilon(x^\epsilon L/D_*)\) in the normalised
square.

For unequal ratios the bin condition implies \(0<|\Delta|\ll D_*/L\). Take \(e_1\mid g\), and a
divisor \(d_1'\mid d_*\) of a fixed squarefree modulus coprime to every moving product. Impose
\(d_1'\mid\Delta\). Then the integers \(j\Pi'/e_1,i\Pi/e_1\) each have size \(O(D_*/e_1)\) and their
nonzero difference is a multiple of \(d_1'\) of size \(O(D_*/(Le_1))\), because \((e_1,d_1')=1\).
There are \(O(D_*/e_1)\) possibilities for the first nonzero signed integer and
\(O(D_*/(Le_1d_1'))\) for the nonzero difference. Either range smaller than its first permitted
nonzero absolute value contributes zero. Factoring the two chosen integers recovers
\(j,\Pi'/e_1,i,\Pi/e_1\) and then all the terminal assignments with divisor multiplicity. Hence
\begin{equation}\label{eq:4}
 \#\{\text{unequal same-bin pairs with } e_1\mid g,\ d_1'\mid\Delta\}
       \ll_\epsilon x^\epsilon D_*^2/(L e_1^2 d_1').
\end{equation}
This counts the union of all bins. Summing \(\varphi(e_1)\sqrt{d_1'}\) times the estimate bounds the
sum of \(g\sqrt{(d_*,\Delta)}\) over unequal pairs, because \(g=\sum_{e_1\mid g}\varphi(e_1)\) and
\(\sqrt{(d_*,\Delta)}\le\sum_{d_1'\mid(d_*,\Delta)}\sqrt{d_1'}\). The two resulting sums are
\(\sum_{e_1\ll x^C}\varphi(e_1)/e_1^2\ll\log x\) and \(\sum_{d_1'\mid
d_*}1/\sqrt{d_1'}\le\tau(d_*)\). The normalised counting measure \(\mu=(L/D_*^2)\sum_{\rm
unequal}\delta_{(\gamma,\gamma')}\) therefore satisfies
\[
 \int 1\,d\mu\ll_\epsilon x^\epsilon,\qquad
 \int g\sqrt{(d_*,\Delta)}\,d\mu\ll_\epsilon x^\epsilon .
\]

\subsection{Complete sums at the surviving primes}

Fix two records. In the direct sum the period of the product divides \(rb_f[\Pi,\Pi']\), with
brackets denoting lcm. We use this common multiple even if a local function has smaller period. At a
prime unique to one moving product, the leading exponential in the product has the form
\(e_p(C/(n+t_0))\), where \(t_0=0\) or \(W_0l\), \(C\ne0\bmod p\). Indeed a contributing mode is
prime to that unique terminal prime in the individual record. Conjugation only changes the sign of
\(C\). At \(p\mid b_f\) (one frozen terminal) both records give the pole at \(n+W_0l=0\), with
combined numerator
\[
 \xi\,\overline{W_0c(b_f/p)}(j\bar\Pi-i\bar\Pi')\pmod p.
\]
At \(p\mid r\) both give the pole at \(n=0\), with numerator
\(\xi\,\overline{(W_0/p)c b_f}(j\bar\Pi-i\bar\Pi')\bmod p\). In both cases the numerator is a unit
times \(\Delta\), since \(\Pi\Pi'\) is invertible. This calculation also holds at a frozen prime
dividing \(l\). A constant term in any individual unique-prime transform has size \(1/(p-1)\). In a
complete sum of an expanded product, possibly translated, each monomial containing such a constant
contributes \(O(1)\) by absolute values. At \(p\mid g\) we allow the full \(O(p)\) without testing
its poles.

At each other prime with nonzero leading numerator, summing against an arbitrary linear twist is
\(O(\sqrt p)\). A single finite simple pole persists after adding the linear term. In the
correlation of a factor with its conjugate shifted by a nonzero class, there are two distinct finite
simple poles, both with nonzero coefficients. A function \(H^p-H+\mathrm{constant}\) with a finite
pole has order divisible by \(p\) there, which rules out degeneracy in both cases. The
rational-function Weil estimate gives this bound for every linear twist, including zero~\cite[(1.1),
(1.12) and Theorem~1.1]{cp}. Deleting the unit exceptions changes the local complete sum by
\(O(1)\), since only a bounded number of residue classes occur per prime. At a prime dividing a
translate difference or a vanishing numerator we use \(O(p)\). Products of the absolute local
constants are \(O_\epsilon(x^\epsilon)\). The coordinate \(n=n_0+kc\,t\) preserves all these
conclusions, including pole separation. The Chinese remainder theorem factors a complete transform
modulo the remaining squarefree \(q_0\) into local transforms at appropriate linear twists. For
\(q_0=1\) the complete transform is just its single value.

\subsection{Completion with the physical phase}

Suppose a periodic function \(F(t)\) of modulus \(q_0\) satisfies
\[
 \left|\sum_{t\bmod q_0}F(t)e_{q_0}(ht)\right|
       \ll_\epsilon x^\epsilon G\sqrt{q_0}\qquad(h\bmod q_0).
\]
Let \(J_c^{-1}\sum_t F(t)w_1(t)e(\phi(t))\) have \(w_1\) smooth on length \(O(J_c)\), as above. We
use \(\phi=\alpha/n\) or \(\phi=\alpha/(n+kc d)-\alpha/n\) for a nonzero integer spacing
\(d=O(J_c)\), on the support where both denominators are positive and comparable to \(V\). Write
\(u=t/J_c\) and \(\Phi(u)=\phi(J_cu)\), so \(n/V=n_0/V+u\). Set
\[
 Y_b=|\alpha|/V\quad\hbox{or}\quad Y_b=(|\alpha|/V)|d|/J_c,
\]
respectively. On the common positive dyad, differentiating \(1/v\) twice gives a quantity of order
one. For the difference, \(2(v+d/J_c)^{-3}-2v^{-3}\) has absolute size comparable to \(|d|/J_c\) by
the mean-value theorem along this positive segment. Thus \(|\Phi''(u)|\asymp Y_b\), and
\(|\Phi^{(i)}(u)|\ll_i Y_b\) for \(i\ge1\). These bounds also cover \(\alpha=0\) in the
nonoscillatory case.

Poisson in \(t\bmod q_0\) gives the sum of the normalised integrals
\[
 {\cal I}_h=\int w_1(J_c u)e(\Phi(u)-hJ_c u/q_0)\,du
\]
times their complete transforms divided by \(q_0\). For \(Y_b>1\), there are \(O(1+q_0Y_b/J_c)\)
modes with \(|h|J_c/q_0\le C(1+Y_b)\). Each costs \(O_\epsilon(x^\epsilon/\sqrt{Y_b})\). Indeed the
derivative of the rescaled phase minus its linear twist is monotone with slope of absolute size
\(\gg Y_b\). The part on which it is at most \(\sqrt{Y_b}\) in absolute value has length
\(O(Y_b^{-1/2})\), and integration by parts on each complementary interval costs the same with the
first-derivative norm of \(w_1\). Apply this on an enclosing interval where both denominators stay
on positive dyads. For \(Y_b\le1\) these modes cost \(O_\epsilon(x^\epsilon(1+q_0/J_c))\) in total.
For the remaining nonzero modes, with \(\lambda_h=|h|J_c/q_0>C(1+Y_b)\), the phase derivative has
size \(\gg\lambda_h\) everywhere. Two integrations by parts give
\(O_\epsilon(x^\epsilon\lambda_h^{-2})\), since the second and third derivatives cost
\(O(Y_b)\ll\lambda_h\) and the amplitude has two scaled derivatives. The sum of these bounds is
\(O_\epsilon(x^\epsilon(1+q_0/J_c))\), by summing \(h^{-2}\) above the cutoff. Combining and
multiplying by \(G/\sqrt{q_0}\) proves the normalised estimate
\begin{equation}\label{eq:5}
 \ll_\epsilon x^\epsilon G\left(q_0^{-1/2}
                 +\frac{\sqrt{q_0(1+Y_b)}}{J_c}\right).
\end{equation}
The curvature argument uses the actual difference, even when two frequencies nearly agree. The
bin-width upper bound for \(Y_b\) can now be inserted on the right.

\subsection{Translation by a divisor of the period}

For this step write a normalised sum as \(I=J_c^{-1}\sum_t D(t)f(t)\), with \(D\) of period \(p_0\)
and bounded by \(x^\epsilon\), and \(f\) containing the remaining periodic part, phase and compact
amplitude. For \(c\le A/2\) take \(a_c=\lfloor A/c\rfloor\ge2\). The prescribed scales give \(p_0
a_c\ll J_c\). Translating the entire sum by \(jp_0\), using the periodicity of \(D\), and averaging
yields the identity
\[
 J_c I=\sum_t D(t)\frac1{a_c}\sum_{j=1}^{a_c} f(t+jp_0).
\]
The union of the shifted supports is contained in an interval of length \(O(J_c)\). Cauchy there,
extension of the squared inner sum by zero to all integers, and a change of the summation variable
give
\[
 |I|^2\ll_\epsilon x^\epsilon\left\{\frac1{a_c}
  +\frac2{a_c^2}\sum_{h=1}^{a_c-1}(a_c-h)
       \left|\frac1{J_c}\sum_t f(t+p_0h)\overline{f(t)}\right|\right\}.
\]
The diagonal uses \(\sum_t|f(t)|^2\ll_\epsilon J_cx^\epsilon\). Both translated amplitudes keep
their derivative bounds, with support on the common positive dyad. For \((p_0,q_0)=1\), the spacing
\(p_0 h\) gives a bad-prime multiplier at most \(\sqrt{(q_0,h)}\) in the complete bound, beyond the
already allowed bad primes. At each fixed record or record pair its average is
\(O_\epsilon(x^\epsilon)\), using
\[
 \frac1{a_c}\sum_{h=1}^{a_c}(q_0,h)
 =\frac1{a_c}\sum_{d\mid q_0}\varphi(d)\lfloor a_c/d\rfloor
 \le\tau(q_0).
\]
All transfer of arithmetic factors outside the shift average below uses this identity before
averaging over records~\cite[Section~4]{irving}, \cite[Proposition~4.12]{polymath}.

\subsection{Four choices of the remaining modulus}

For a scale \({\cal Q}\) put \(U_c({\cal Q},Y)={\cal Q}^{-1/2}+\sqrt{{\cal Q}(1+Y)}/J_c\). We keep
the arithmetic weight explicit until the appropriate average. Factors \(x^{O(\eta)}\) in \(1+Y\) can
be absorbed into the final \(x^\epsilon\).

\paragraph{Direct completion.} For an unequal pair retain the entire period \(q_0=r b_f[\Pi,\Pi']\).
Then \(q_0g\asymp{\cal Q}=R W^{2+\nu}\), and the local argument gives \(G\ll_\epsilon
x^\epsilon\sqrt{g\,(r b_f,\Delta)}\). The two terms of the completion bound consequently cost, up to
constants and \(x^\epsilon\),
\[
 \frac{g\sqrt{(r b_f,\Delta)}}{\sqrt{\cal Q}},\qquad
 \sqrt{(r b_f,\Delta)}\,\frac{\sqrt{{\cal Q}(1+Tx^\eta/L)}}{J_c}.
\]
Taking \(d_*=r b_f\) in the determinant count pays both weights in the \(\mu\)-integral. Adding the
coincident contribution and taking the square root from the bin inequality bounds the absolute
normalised sum by
\[
 \ll_\epsilon x^\epsilon
       \left[(L/D_*)^{1/2}+U_c({\cal Q},Tx^\eta/L)^{1/2}\right].
\]

\paragraph{Translate by the outer divisor.} On an unequal pair put the local factor at \(r\),
including its unit mask, into \(D(t)\) of period \(p_0=r\). Then \(q_0=b_f[\Pi,\Pi']\),
\(q_0g\asymp{\cal Q}=W^{2+\nu}\), and \(r\) is a unit at every prime of \(q_0\). In a translate
difference the shared moving primes cost \(g^{1/2}\), the frozen primes cost \((b_f,\Delta)^{1/2}\),
and coincidences of the translates cost \((q_0,h)^{1/2}\) beyond these factors. All are multipliers
of the square-root complete bound. The real phase has size
\[
 Y_b\ll (Tx^\eta/L)\,r h/J_c
       \le Y_{\rm out}:=(CTx^\eta/L)\,r a_c/J_c .
\]
Pay \((q_0,h)^{1/2}\) at fixed records by the shift average. Substituting \(q_0\asymp{\cal Q}/g\) gives
\[
 |I_{\gamma,\gamma'}|^2\ll_\epsilon x^\epsilon
 [a_c^{-1}+g\sqrt{(b_f,\Delta)}\,U_c({\cal Q},Y_{\rm out})].
\]
Integrate \(|I|\) against \(\mu\) using \(\int |I|\,d\mu\le(\int1\,d\mu\int |I|^2\,d\mu)^{1/2}\),
with \(d_*=b_f\) in the count. After the bin square root the unequal part is
\(\ll_\epsilon x^\epsilon[a_c^{-1}+U_c({\cal Q},Y_{\rm out})]^{1/4}\).
The coincident cost is again \(\ll_\epsilon x^\epsilon(L/D_*)^{1/2}\). These calculations allow both
\(\nu=1,2\) whenever the corresponding outer-period row is used.

\paragraph{Translate by the moving pair.} Freeze \(a_2=b_f\), take \(\nu=1\), and write the two
moving terminals as \(a_1,\widetilde a_1\). For the actual pair use
\[
 p_0=[a_1,\widetilde a_1]=a_1\widetilde a_1/g,\qquad
 q_0=r b_f\asymp{\cal Q}=RW .
\]
All moving-prime factors, even those at \(g\), divide the period of \(D(t)\). Choose \(D\) as their
product, of period dividing \(p_0\) and supremum \(O_\epsilon(x^\epsilon)\). Both \(a_1\) and
\(\widetilde a_1\) are prime to \(rb_f\), hence so is their lcm. Its size is at most \(C W^2\). We
never replace \(p_0\) by that real upper scale in an arithmetic shift. The only remaining poles have
base \(n\) at \(r\) and \(n+W_0l\) at \(b_f\). At \(p\mid q_0\) with \(p\nmid h\Delta\), the two
pole locations in the leading correlation differ by \(kc\,p_0h\ne0\bmod p\). Both residues are
nonzero, by the two explicit numerators above. The local bound is \(O(\sqrt p)\) at every linear
twist. With \(p\mid\Delta\) or \(p\mid h\), \(O(p)\) suffices. Thus
\[
 G\ll_\epsilon x^\epsilon\sqrt{(r b_f,\Delta)(q_0,h)},\qquad
 Y_b\ll (Tx^\eta/L)\,p_0 h/J_c
       \le Y_{\rm mov}:=(CTx^\eta/L)\,W^2a_c/J_c .
\]
There is no shared-prime multiplier from the removed period. Applying completion and summing the
shifts at this pair gives
\[
 |I_{\gamma,\gamma'}|^2\ll_\epsilon x^\epsilon
      [a_c^{-1}+\sqrt{(rb_f,\Delta)}\,U_c({\cal Q},Y_{\rm mov})].
\]
The upper bound on \(Y_{\rm mov}\) is independent of the moving pair. The weighted determinant count
with \(d_*=rb_f\) bounds the integral of its gcd multiplier. Cauchy in \(\mu\) and then the bin
square root give exactly
\[
 \ll_\epsilon x^\epsilon
 \left[(L/D_*)^{1/2}+
                  \{a_c^{-1}+U_c(RW,Y_{\rm mov})\}^{1/4}\right].
\]
This order of the two squares permits arbitrary \(\beta_n\) and joint signed modulus weights. The
determinant diagonal was removed before choosing the pair's period. For instance \(k=4,\ r=5,\ c=3,\
b_f=11,\ (a_1,\widetilde a_1)=(13,17),\ (j,i)=(1,3)\) give \(p_0=221,\ \Delta=-22\). For a common
target prime to \(3\cdot5\cdot11\cdot13\cdot17\), the frozen leading numerator vanishes at 11 even
when \(11\mid l\). At 5 it is nonzero. A shift with \(5\nmid h\) leaves two distinct poles there.

\paragraph{A single record with a smooth second variable.} Return to the Poisson expression
\emph{before} the bin square and fix \(a_1,a_2,j\). The function
\(\beta_n\overline{\beta_{n'}}A_\gamma(n)\) is smooth on the progression by hypothesis, also after
division of the original smooth slot. Its scaled derivatives obey the same bounds. Keep it inside
\(f\). Remove the factor at \(a_1\), with period \(p_0=a_1\). The remaining period is \(q_0=r
a_2\asymp{\cal Q}=RW\). Each factor of \(a_1\) is coprime to \(q_0\). At \(p\mid r\) the single
numerator is \(j\) times a unit. At \(p\mid a_2\), a record with \(p\mid j\) contributes zero in the
original transform. For every surviving \(p\mid a_2\) the leading pole at \(n+W_0l=0\) has nonzero
coefficient. The shift by the integer \(a_1h\) now gives
\[
 G\ll_\epsilon x^\epsilon\sqrt{(r,j)(q_0,h)},\qquad
 Y_b\ll Tx^\eta a_1 h/J_c
       \le Y_{\rm sm}:=CTx^\eta W a_c/J_c .
\]
Let \(I_\gamma\) denote the single-record sum divided by \(J_c\), with its scalar omitted. The
translation and completion estimates, followed by the shift average at this record, give
\[
 |I_\gamma|^2\ll_\epsilon x^\epsilon
       [a_c^{-1}+\sqrt{(r,j)}\,U_c(RW,Y_{\rm sm})].
\]
Sum with reference mass \(B_0W^2\) over the two terminals and all nonzero signed modes. At fixed
terminals,
\(\sum_{1\le |j|\le B_0}(r,j)\le 2\sum_{d\mid r}\varphi(d)\lfloor B_0/d\rfloor\le2B_0\tau(r)\).
Thus the squared bound averages to \(O_\epsilon(x^\epsilon[a_c^{-1}+U_c(RW,Y_{\rm sm})])\). Cauchy
for the mean absolute value takes \emph{one} square root. There is neither a coincident-frequency
cost nor a bin multiplier in this calculation.

\subsection{Restoring the shared divisor, shifts and outer square}

The preceding normalised bounds apply separately for each \(r,l,c,n_0\) and each frozen terminal.
Denote the bound at \(c\), without its harmless \(x^\epsilon\), by \(E_c\). In the one-moving case
sum \(O(W)\) choices of \(b_f\) times \(D_*\asymp B_0W\). The two-moving case has \(D_*\asymp
B_0W^2\), and the smooth case uses that same reference mass directly. Sum at most \(kc\) classes,
each with normalisation \(J_c\), so that \(kcJ_c=V\). Restore \(c/Z\) from Poisson and \((c,l)/c\)
from the shared primes. At a fixed \(r\), the absolute resulting contribution at \(c\) to the first
square is at most
\[
 \begin{split}
 &\ll_\epsilon x^\epsilon\frac cZ\,V\, B_0W^2
                   \sum_{0<|l|\ll K}\frac{(c,l)}c\, E_c\\
 &\ll_\epsilon x^\epsilon\,\frac{KVS^2}{c^3} E_c .
 \end{split}
\]
Indeed \(\sum_{0<|l|\ll K}(c,l)\ll K\tau(c)\) by the divisor sum, \(W=S/c\), and \(cB_0/Z=x^\eta\).
This extraction is made with the \emph{absolute value of the fixed-class scalar}. No averaging under
a complex sign or independence of terminal weights is required. With every inner sum estimated
trivially the same formula holds with \(E_c=1\). Hence in all translated cases the part \(c>A/2\),
where \(a_c\) could be too short, costs \(O_\epsilon(x^\epsilon KVS^2 A^{-2})\) per \(r\).

For the remaining range let \(\mathcal D={\cal Q}|_{c=1}\) denote the dyadic scale, and write
\({\cal Q}=\mathcal D/c^\lambda\). In the direct and outer cases \(\lambda=2+\nu\). In the moving
and smooth cases \(\lambda=1\). The three translating periods are bounded by constants times
\(P_0=R,S^2,S\), respectively. Since \(a_c\asymp A/c,\ J_c=J/c\), the phase bounds above are
respectively at most \(C Tx^\eta P_0 A/(LJ)\) in the arbitrary cases and \(C Tx^\eta P_0 A/J\) on
the smooth row. For moving and smooth periods the sharper bounds include \(c^{-2}\) and \(c^{-1}\),
respectively. In particular the shift support requirement follows from \(P_0A\ll J\) for every
\(c\le A/2\).

For an explicit check of the \(c\)-sum, if the power of \(U_c\) in the unsquared normalised record
bound is \(\gamma\), its two terms grow relative to \(c=1\) by at most \(c^{\lambda\gamma/2}\) and
\(c^{(1-\lambda/2)\gamma}\). This follows by substituting \({\cal Q}=\mathcal D/c^\lambda,\
J_c=J/c\) separately in the two summands. Here \(\gamma=1/2\) for direct and smooth, and \(1/4\) for
the two arbitrary translates. The shift diagonal grows by \(c^\gamma\) on a translated row. The
separate bin diagonal has
\[
  (L/D_*)^{1/2}
   =(L/(Z S^\nu x^\eta))^{1/2}\,c^{(1+\nu)/2}.
\]
All exponents of \(c\) are at most \(3/2\), so \(\sum_{c\ge1}c^{-3}c^{3/2}<\infty\). The tail cost
after the outer normalisation is \(O_\epsilon(x^\epsilon ZA^{-2})\), bounded by its row's
shift-diagonal allowance.

Finally multiply the variance at each \(r\) by \(RU\), sum \(O(R)\) moduli \(r\), and divide by
\((H_*/k)^2\). The common off-diagonal prefactor is
\[
 \frac{R^2U KVS^2}{(H_*/k)^2}=Z\,\frac{UV}{X}\asymp Z .
\]
The bin term becomes \((ZL/S^\nu)^{1/2}\) after absorbing \(x^{-\eta/2}\). Direct completion
contributes \(Z[\mathcal D^{-1/4}+\mathcal D^{1/4}J^{-1/2}(1+T/L)^{1/4}]\) with \(\mathcal
D=RS^{2+\nu}\). The arbitrary translations give \(Z[A^{-1/4}+\mathcal D^{-1/8}+\mathcal
D^{1/8}J^{-1/4}(1+TP_0A/(LJ))^{1/8}]\), with \((P_0,\mathcal D)=(R,S^{2+\nu})\) or \((S^2,RS)\). The
smooth translation gives \(Z[A^{-1/2}+(RS)^{-1/4}+(RS)^{1/4}J^{-1/2}(1+TSA/J)^{1/4}]\). Together
with the two original diagonals this proves the estimates stated in Proposition~\ref{prop:disp}
below. The argument permits \(r=1\) and composite or unit moving factors, with empty products equal
to one.

\paragraph{Full-interval specialization.} To compare with Polymath8a, set \(k=1,\ H_*=X=UV,\
T=L=1,\ \nu=2\). In their notation \(M=U,\ N_{\rm PM}=V,\ Q=S\). Then \(Z=RQ^2/M,\ J=N_{\rm PM}\).
The square of the bin term is \(R/M\), and the square of the incomplete direct term, up to the
constant from \(1+T\), is \(Q^6R^{5/2}/(M^2N_{\rm PM})\). These are the two corresponding terms of
\cite[(5.36) and Remark~5.11]{polymath}. The short physical window here introduces the factor \(T\),
the signed bin width, and the derivative at the actual reciprocal phase.

\begin{proposition}[Short-interval dispersion]\label{prop:disp}
Use the hypotheses and scales of \eqlink{2}. Write \(L\ge1\) for the bin parameter,
\(m\in\{1,2\}\) for the number of moving terminals, and \(B_m=(ZL/S^m)^{1/2}\).
For each of the following choices of \(\mathcal R\) we have
\begin{equation}\label{eq:6}
 \frac{\lvert\mathcal E\rvert^2}{(H'/k)^2}
 \ll_\epsilon x^\epsilon\bigl(K^{-1}+S^{-1}+\mathcal R\bigr).
\end{equation}
\emph{Direct completion.} For \(m=1,2\) take \(\mathcal D=RS^{2+m}\) and
\[
 \mathcal R=B_m+Z\left[\mathcal D^{-1/4}+
          \mathcal D^{1/4}J^{-1/2}(1+T/L)^{1/4}\right].
\]
\emph{Translation with arbitrary coefficients.} For either
\((P_0,\mathcal D)=(R,S^{2+m})\) with \(m=1,2\), or
\((P_0,\mathcal D)=(S^2,RS)\) with \(m=1\), take
\[
 \mathcal R=B_m+Z\left[A^{-1/4}+\mathcal D^{-1/8}
       +\left(\frac{\sqrt{\mathcal D}}{J}\right)^{1/4}
        \left(1+\frac{T P_0 A}{LJ}\right)^{1/8}\right].
\]
\emph{Translation with a smooth second variable.} When the coefficient on the
\(n\)-dyad is smooth with the scaled derivative bounds used above, take \(P_0=S\) and
\[
 \mathcal R=Z\left[A^{-1/2}+(RS)^{-1/4}
       +(RS)^{1/4}J^{-1/2}(1+TSA/J)^{1/4}\right].
\]
Each translated estimate requires \(A\ge2\) and \(P_0A\ll J\).
\end{proposition}

Indeed the calculation above includes the two first-square diagonals in every case.
Summation over the common divisor \(c\) changes the bin term \(Z(L/D_*)^{1/2}\)
to \(B_m\), up to the allowed \(x^\epsilon\). The cell tests in
\seclink{7} verify the size conditions with a fixed power to spare.

\section{Factoring the physical variables and the sieve moduli}\label{sec:6}

For the unmarked original lower polynomial use level \(D_0\), sifting limit \(x^a\). For a mark of
exponent \(t=\log_x q\in[a,b)\), the \emph{total} level \(D(t)\) and physical split threshold
\(u_0\) come from \seclink{7}. Write \(D'=x^{D(t)}/q\) for the residual level and sift to
\(z_q=\min(x^a,\sqrt{D'})\). This upper polynomial majorizes \(S_{x^a}\), since \(S_{x^a}\le
S_{z_q}\). Its upper Rosser support has the same cubic tests. For a switched upper polynomial the
baseline is \(D_0\), with sifting limit \(x^{D_0/2}\). When a particular split admits level
\(D>D_0\), use \(x^{D/2}\) with that level. Each assertion below concerns a whole signed polynomial.

\paragraph{Physical localisation.} The original sequence is the prime indicator. A switched sequence
is a product of three or four prime indicators on their individual size ranges. For switching, use a
nonnegative smooth partition of unity in each \(\log p_i\), for example translates of a fixed bump
normalised by their sum, on overlapping intervals of width \(O(\mathcal L^{-2})\). Keep boxes whose
supports meet the sorted region and the physical interval. The weights on all boxes containing a
given admissible tuple sum to one. Each box sum is over independent labelled prime ranges, including
every ordering in that box.

Use a common level on each whole box. For a box meeting more than one cell for the raw physical
split, the usable level is \(\min_{i\ {\rm touched}}\max(D_0,D_i)\), where \(D_i\) is the extra
level on cell \(i\). Use \(D_0\) on shapes without the extra split. A guarantee with power slack
persists under \(O(1/\mathcal L)\) displacement. The number of boxes is a log power. Their added
mass tends to zero in the limiting exponent integrals by dominated convergence, since the finitely
many sorting, cutoff and level boundaries have measure zero and every prime exponent stays bounded
away from zero. The positive upper polynomial permits this enlargement. The resulting parent cutoffs
are smooth when their variables are expanded in \eqlink{6}.

One may smooth the total window by a cutoff with transition width \(H/\mathcal L^{C_1}\), using an
inner cutoff for the positive unmarked rough count and an outer cutoff for the positive debits in
\seclink{1}. Alternatively a collar in the original full-class sum costs \(O((H/k)\mathcal
L^{C-C_1}+x^{D+\epsilon})\) because genuine products have bounded ordered multiplicity, and an
individual integer modulus contributes \(O(H/(kd\mathcal L^{C_1})+1)\). This estimate is applied
before expansion of either the projectors or the prime indicators. Enlarging \(C_1\) gives any
requested log accuracy. The model integral of a smoothed window has the corresponding limiting mass.

\paragraph{Choice of physical factors at high conductor.} For a raw switched split eligible for the
extra levels of \seclink{7} use the product of the original prime coefficients on each side, with
divisor-bounded weights. For a baseline or marked row, fix \(c=d/e\) and retain \(G_e\). Replace
each prime indicator on its own physical parent by \(\Lambda(y)/\log y\). A proper power in a
switched parent of size \(\ge x^{a-o(1)}\) costs in total
\(O_\epsilon(x^\epsilon((H/k)x^{-a/2+o(1)}+\sqrt x))\) across the error sum. Indeed it is divisible
by an actual prime power \(w=p^j,\ j\ge2,\ w\ge x^{a-o(1)}\). The sum of \(1/w\) over these powers
is \(\ll x^{-a/2+o(1)}\) by partial summation from their count \(O(\sqrt t\log t)\). There are
\(O(\sqrt x\log x)\) powers up to \(2x\), and an odd \(w\) imposes one class together with \(k\).
Divisor multiplicities allow \(x^\epsilon\). Even after taking absolute values in the conductor
expansion, the total modulus weight on each site is \(\ll x^\epsilon\). Expanding \(|G_e|\) as in
\seclink{4} confines the retained divisors to \(|N-y|\) with divisor multiplicity, and the omitted
parts sum with reciprocal totients. Here \(0<|N-y|\asymp x\). This also removes proper powers in the
original prime, taking \(w=y\). On the true prime part \(\Lambda(p)/\log p=1\).

Apply Heath-Brown's identity of order 10 separately to each physical \(\Lambda\) parent, with
truncation \((3x)^{1/10}\), or a smaller valid truncation from the individual dyad. Explicitly the
terms of order \(j\le10\) have coefficient \((-1)^{j-1}\binom{10}{j}\) and convolution \(\mu_{\le
X_0}^{*j}*\mathbf1^{*(j-1)}*\log\). The remainder has support above \(X_0^{10}\). On further smooth
dyads all truncated Möbius slots have exponent at most \(0.1+o(1)\), and the others are free, plain
or logarithmic. Parent log cutoffs and \(1/\log y\) separate by Mellin inversion in the parent
product. Their derivatives on log scale are polylogarithmic, so the Mellin \(L^1\) cost is
polylogarithmic. Truncating at \(|t|\le x^\eta\) has arbitrarily high power accuracy by integration
by parts with the derivative order chosen after \(\eta\). A free slot twisted by such a frequency
has derivatives \(O_i(x^{O_i(\eta)})\) on its dyad. In Type I counting its variation costs
\(O(x^{O(\eta)})\). Grouped arbitrary coefficients remain divisor bounded. A product of a fixed
number of dyads meets only a bounded number of dyads at its grouped length. Truncated Möbius
endpoints are kept in their own small slots~\cite[Lemma~1, pp.~61--62]{hb}.

Normalize the exponents in a physical tuple to sum to one. This changes each actual dyadic exponent
by \(O(1/\mathcal L)\). Take a partition maximizing its shorter side \(v\). If \(v\ge u_0\) we use
the arbitrary split in \eqlink{6}. Otherwise each constituent on the heavy side has exponent at
least \(1-2v\) because moving a smaller positive member to the other side would increase the
minimum. Unit slots can be suppressed. There are at most two such members because \(3(1-2v)>1-v\)
when \(v<u_0<0.4\). One has exponent at least \((1-u_0)/2>0.30\), hence is free. If its exponent
lies between \((1-u_0)/2\) and \(u_0\), use the smooth line of \eqlink{6}. Between \(u_0\) and
\(1/2\) use it as an arbitrary side, and between \(1/2\) and 0.530 use its complement, of exponent
at least 0.470. Above 0.530, sum the free variable alone. For each complementary tuple and each
original modulus, expand \(G_e\) and the induced units into classes. Their total coefficient in
absolute value is \(O(x^\epsilon)\). The leading interval-length terms cancel by the zero mean of
\(G_e\) at any retained prime, or the whole sum vanishes when the complementary product is a nonunit
at a required prime. Partial summation on the free variable costs \(O(x^\epsilon)\) per modulus and
complementary tuple. Hence the error is \(O(x^{1-0.530+D_0+\epsilon})\), saving a power against
\(H/k\) since the exponent is 0.941055. All marked levels are at most \(D_0\). The six-millionth
padding at physical transitions in \seclink{7} covers the \(o(1)\) changes. The raw extra levels use
a specified split of the \emph{true} product and need no Heath-Brown expansion.

\paragraph{Modulus factorization and the inducing units.} For the chosen physical dyad \seclink{7}
gives capacities \(x^\rho,x^\sigma\) with \(\rho+\sigma=D\). On upper support the cubic tests in
\seclink{2} imply
\[
          p_1\cdots p_{i-1}p_i^2\le x^D
\]
at each index by using the current odd test or the preceding odd test and \(p_i\le p_{i-1}\). The
lower support uses the even tests and their successors, with the initial square already verified.
Greedily put each decreasing prime into a capacity that fits, choosing one deterministically in a
tie. If neither fits, the product already placed exceeds \(x^D/p_i^2\), a contradiction. In a marked
upper term put \emph{the prescribed prime \(q\) first} into a capacity that fits it. The remaining
capacities have product \(x^D/q\), exactly the level of the residual upper support, so its square
tests prove the same packing. The slack at each cap also permits assigning a prime endpoint to the
next band.

An unmarked witness for level \(D_i\) remains valid when a box is sifted at any smaller \(d\le
D_i\). Keep the \emph{same capacities} for \(D_i\). Each square test for the smaller polynomial
bounds its prefix by \(x^d\le x^{D_i}\), so the greedy argument still packs every modulus. The
restriction to high \(e\), the lower bound on the terminal, and the estimates for arbitrary joint
weights in \eqlink{6} are the same. This proves the lower-level assertion used for a box meeting two
cells. In the price integral one can also upper-bound the separate positive model costs using the
largest \(1/d\) on a cell.

Pack the entire original modulus by this rule and restrict the factorization to \(e=e_1e_2\). Then
\(e_1\le x^\rho,\ e_2\le x^\sigma,\ e_2>x^{\theta-\rho}\). Expand \(G_{e_1}\) back into classes and
missing unit factors. With \(c'\mid e_1\) omitted, \(r=e_1/c',\ s=e_2\), the remaining class is
\(b_r\bmod kr\) and the primitive factor is \(G_s\). Before using \eqlink{6}, fix \(c,c'\) with
absolute coefficient \(1/(\varphi(c)\varphi(c'))\). At fixed \(c,c',r,s\) the original modulus is
determined. Mark choices and all bounded multiplicities can go in \(\lambda_{r,s}\). The caps apply
to the \emph{actual} \(r,s\), including small \(r\) and the lower bound on \(s\). For arbitrary
groups the coprimality at \(cc'\) splits on their coefficients.

For a smooth slot \(n\) remove \(1_{(n,cc')=1}\) by Möbius inversion and put \(n=d_1 n_0,\ d_1\mid
cc'\). If \(d_1>x^{10^{-9}}\), expand \(|G_s|\) in divisors \(d'\mid s\). The integer products are
now multiples of \(d_1\) in a class modulo \(krd'\), with \((d_1,krd')=1\). For fixed divisors their
count with multiplicity is
\[
        \ll x^\epsilon\{H/(krd'd_1)+1\}/\varphi(s/d').
\]
Summing the \(1/d_1\) term with its saving, the other factors have harmonic or divisor cost
\(O(x^\epsilon)\). For the endpoint term \(cc'rs\le x^D\) gives \(O(x^{D+\epsilon})\) choices with
multiplicity. Thus the discarded part costs
\(O_\epsilon((H/k)x^{-10^{-9}+\epsilon}+x^{D+\epsilon})\). For smaller \(d_1\) replace
\((X,H',V)=(x,H,V_{\rm old})\) with \((x,H,V_{\rm old})/d_1\) in \eqlink{2}, retaining the full
original logarithmic height for the exponents. The class is now \(C/d_1\bmod k\), the odd target
\(N/d_1\) is a rational unit at each retained prime, \(T,Z\) stay fixed and \(J,K\) lose at most
\(x^{10^{-9}}\). The unit part on the arbitrary group stays in its coefficients. The new
normalisation is \((H/(kd_1))^2\). Both small-divisor losses are covered with room in \seclink{7}.
The dyadic sums, reciprocal cofactor sums and divisor choices cost \(O_\epsilon(x^\epsilon)\). In
particular the squarefree Euler-product bound in \seclink{2} applies separately to \(c,c'\), also
with \(\tau(cc')^C\). Choose the total small exponent loss below \(10^{-10}\) after fixing the
\(10^{-9}\) inducing cutoff. This proves the high-conductor reduction to \eqlink{6} without assuming
an unweighted level of distribution.

\section{Distribution levels for the marked and switched sums}\label{sec:7}

In this section exponents are integers in millionths, so \(h=955285,\ h_0=955235,\ \theta=455155,\
\tau=44715\). Decimal examples below use unscaled exponents. For the marked bands the split
threshold \(u_0\), cap on the designated mark, and total level are as follows. Select the first cap
reaching that mark. For the unmarked baseline use the first row with no mark.

\begin{table}[htbp]
\centering
\caption{Marked bands. The split threshold, mark cap and total level are in millionths.
Read down the left block, then down the right block.}\label{tab:band}
\begin{tabular}{rrr@{\qquad\qquad}rrr}
\toprule
\(u_0\) & \(t_{\max}\) & \(D\) & \(u_0\) & \(t_{\max}\) & \(D\)\\
\midrule
387300 & 261135 & 471055 & 362000 & 273785 & 463435 \\
386000 & 261785 & 470635 & 359000 & 275285 & 462535 \\
383000 & 263285 & 469735 & 356000 & 276785 & 461635 \\
380000 & 264785 & 468835 & 353000 & 278285 & 460735 \\
377000 & 266285 & 467935 & 350000 & 279785 & 459835 \\
374000 & 267785 & 467035 & 347000 & 281285 & 458935 \\
371000 & 269285 & 466135 & 344000 & 282785 & 458035 \\
368000 & 270785 & 465235 & 341000 & 284285 & 457135 \\
365000 & 272285 & 464335 &  &  &  \\
\bottomrule
\end{tabular}
\end{table}

For example \(a\le t\le.261135\) uses 0.471055, and \(0.281285<t<b\) uses 0.458035. The sixteenth
cap already exceeds \(b\). The seventeenth row is checked as well.

The physical smooth slot is covered from \((10^6-u_0)/2-6\) to \(u_0+6\), and the arbitrary split
from \(u_0-6\) to \(500000\), in closed cells of width at most 160. The independent extra table for
an unmarked \emph{raw} product is on 334 closed cells of width 500 starting at 333000. The first
listing in \appcert{} specifies each of its levels, including the maximum with the baseline, by
finite integer operations. Its binary search only supplies candidates. The final substitution at
each retained level proves sufficiency without an assumption about monotonicity of the search.

To check \eqlink{6}, let \(v\in[v_0,v_1]\) be the physical exponent, \(\delta\in[0,50]\) the
exponent of \(F\), and let \(r,s\) now denote the \emph{actual exponents} of the moduli \(R,S\).
Test the rectangle \(0\le r\le\rho,\ \theta-\rho\le s\le\sigma\), \(\rho+\sigma=D\), in these units.
Use \(j=v-\delta-1\) as a lower exponent for \(J\) and \(h+v-10^6-\delta-r-1\) for \(K\). The one
millionth subtracted covers the factor 2 in \(k=2F\), bounded dyadic ratios for large \(x\), and the
\(10^{-9}\) rescaling. The exponent of \(Z\) is \(z=\delta+r+2s+v-h\) up to \(o(1)\). Put
\(\beta=10^6\log_x L,\ t=10^6\log_x A\). Rounding \(A,L\) to integer sizes costs constants.

Before using a method, require positive margins for \(K,S,J/S,H'/(kRS^2)\). In millionths these are
\(h+v-10^6-\delta-r-1,\ s,\ j-s,\ h-\delta-r-2s\). In the last test a divided smooth slot can lose
another \(10^{-9}\) in unscaled exponents. The smallest certified surplus exceeds that loss. Check
separately that at least one modulus capacity takes the prescribed mark.

Put \(z_{\max}=D+\sigma+v_1-h_0\) in these units. A direct method may choose \(\beta=0\) or
\(m\sigma-z_{\max}-100\) when nonnegative. A translated arbitrary method takes
\(\beta=m\sigma-z_{\max}-100\ge0,\ t=4(z_{\max})_++100\). A smooth translate takes
\(t=2(z_{\max})_++100\) and uses no bins. With \(y_+=\max(y,0)\), the additional margins obtained
directly from \eqlink{6} are the following.

\smallskip\noindent For direct completion let \(c=r+(2+m)s\). The three margins are
  \[
    (ms-z-\beta)/2,\qquad c/4-z,\qquad j/2-c/4-z-(\tau-\beta)_+/4 .
  \]
\smallskip\noindent For an arbitrary translated sum put \((p,c)=(r,(2+m)s)\) for the outer translate
and \((p,c)=(2s,r+s),\,m=1\) for the moving translate. The margins are
  \[
     (ms-z-\beta)/2,\quad j-p-t,\quad t/4-z,\quad c/8-z,\quad
        \{2j-c-8z-(\tau+p+t-j-\beta)_+\}/8 .
  \]
\smallskip\noindent For a smooth translate put \(c=r+s\). The margins are
  \[
    j-s-t,\quad t/2-z,\quad c/4-z,\quad
       \{2j-c-4z-(\tau+s+t-j)_+\}/4 .
  \]

The factors of eight in the arbitrary translated formula come from the translation and bin square
roots. With bin and translate sizes fixed, each margin is affine or an affine function minus a
positive part of an affine function. It is concave on the rectangle in \((\delta,v,r,s)\), so its
least value occurs at a corner. Test a single bin width on \emph{all 16 corners} before comparing
bin widths. The listing works in eighth-millionths to evaluate these rational margins as integers.

The program in \appcert{} checks 19,740 cells. Its least margins (in eighths of a millionth) are
124, 304, 200, 200, 200 and 400 for the two direct methods, the moving translate, the two outer
translates and the smooth translate respectively. Thus the smallest squared saving or domain surplus
tested is 0.0000155 before arbitrarily small losses. This proves a power saving in \eqlink{2} over
the entire joint range, including at \(F=1\). For example the direct one-moving-terminal witness on
\([0.467000,0.467500]\) uses \(D=0.487704,\ \rho=0.421035,\ \sigma=0.066669\) and \(L=1\). The
largest limiting \(Z\)-exponent is 0.066638, so \(\sqrt{Z/S}\) has squared-bound saving
\((0.066669-0.066638)/2=0.0000155\). At the last used marked tier, the smooth cell
\([0.327994,0.328154]\) uses \(D=0.458035,\ \rho=0.282905,\ \sigma=0.175130\). The outer capacity
fits every mark through 0.282785 and the actual terminal exponent exceeds 0.172250. Taking the
square root of \eqlink{6}, the \(10^{-9}\) inducing tail and all fixed losses into account gives
power saving for the high-conductor sum. Together with \seclink{3} this proves the signed model
substitution. In particular the \(19\,740\) cells test \(315\,840\) corners with multiplicity.

\section{The sieve integrals and the final coefficient}\label{sec:8}

Define
\[
 C_N=\prod_{\ell>2}\left(1-\frac1{(\ell-1)^2}\right)
           \prod_{\substack{\ell\mid N\\\ell>2}}\frac{\ell-1}{\ell-2}
\]
over primes. At every odd prime, \(1-1/(\ell-1)=(1-1/\ell)(1-1/(\ell-1)^2)\). The infinite product
of the second factors converges with relative tail \(1+O(1/z)\) above \(z\). Mertens' product for
the first factors therefore gives
\(V_N(x^\alpha)=(1+o(1))\,2e^{-\gamma}C_N/(\alpha\mathcal L)\)
uniformly on the fixed positive range of \(\alpha\) used here, because the \(\ell\mid N,\ \ell\ge
x^\alpha\) factors omitted from the finite product change it by \(1+O(x^{-\alpha}\log
x)\)~\cite[Chapter~2]{mvbook}.

\subsection{The original and marked primes}

Thus \(M_a\gg H/(F\mathcal L^2)\). The original lower coefficient in its units is \(f_1(D_0/a)\).
The marked upper coefficient including its half-weight is
\[
                  \tfrac12\int_a^b F_1((D(t)-t)/a)\,dt/t .
\]
For \(s_q=(D(t)-t)/a<2\) the cutoff \(z_q=\sqrt{x^{D(t)}/q}\) in \seclink{6} uses the upper model at
2. The uniform Euler product gives \(V_N(z_q)F_1(2)/V_N(x^a)=(1+o(1))\,2e^\gamma/s_q\), the same
upper coefficient as in \eqlink{8}. For \(s_q\ge2\) the cutoff is \(x^a\). The separate congruence
for \(q\) contributes \(1/(q-1)\), with its residual level \(x^{D(t)}/q\). Summing eligible \(q\) on
each fixed band gives \(dt/t\) by partial summation. The uniform upper-model error is multiplied by
a total \(\sum_{x^a\le q<x^b}1/(q-1)=O(1)\), and the excluded \(q\mid N\) cost \(o(1)\).

For each switched ordered box, an upper polynomial at level \(x^d\) sifted to \(x^{d/2}\) has model
\emph{at most}
\[
        (1+o(1))\frac{4 C_N}{F d\mathcal L}
           \quad\hbox{per unit of continuous product mass }Y .
\]
This is the upper model inequality at \(s=2,\ F_1(2)=e^\gamma\). Each box also has the signed error
already estimated. To sum the box estimates, change the last coordinate to the physical total \(y\).
Its Jacobian is \(1/(u_1\cdots u_{j-1})\). With \(u_i=x^{t_i}\) and \(y=x+O(H)\),
\[
  \frac{Y}{H/\mathcal L}
   =\int \frac{dy}{H}\int
      \frac{\text{box weights}\ dt_1\cdots dt_{j-1}}{t_1\cdots t_{j-1}
           (\log_x y-\sum_{i<j}t_i)} .
\]
Each coordinate stays bounded away from zero. At each tuple the sum of the nonnegative box weights
is at most one. Hence \(\sum_{\rm boxes}Y\ll H/\mathcal L\). The uniform \(o(1)\) in the switched
model is multiplied by that total mass, and in the signed discrepancies one chooses the log saving
larger than the fixed exponent counting the boxes.

Rescale \(y\) to a bounded interval by \(y=x+H t\). Off the finitely many sorting, sector and level
boundaries, every box with nonzero weight eventually gives the same limiting sector and level for
the fixed exponent coordinates. There the full partition sums to one if the tuple is selected and
zero otherwise. Since \(\log_x y=1+o(1)\) uniformly, dominated convergence gives the limiting
measure \(d\mu_j=dt_1\cdots dt_{j-1}/(t_1\cdots t_j)\) on the sorted simplex \(\sum t_i=1\),
including the piecewise factor \(1/d\) from the box level. Consequently the upper cost in \(M_a\)
units is \(E_*a\,d\mu_j/d\) times the sector's physical weight. Using a minimum level across a cell
enlarges this positive cost. All three debits refer to the same local \(V_N\) and the same
\(F=\varphi(k)\) as the original lower bound~\cite[Section~4]{iwaniec}.

\subsection{The two linear-sieve functions}

The following formulas have the common positive factor \(E_*\) removed. With \(s=D_0/a\in(5,6)\),
the original lower price divided by \(E_*\) is
\begin{equation}\label{eq:7}
 \frac1s\left\{\log(s-1)+
       \int_3^{s-1}\frac{\log(u-2)}{u-1}\log\frac{s-1}{u}\,du\right\}.
\end{equation}
Indeed \(sF_1(s)/E_*=1+\int_3^s\log(u-2)\,du/(u-1)\) for \(3<s<5\), with just the constant 1 on the
right when \(1\le s\le3\). Integrate the lower delay equation in \seclink{2} and exchange the two
integrals to obtain \eqlink{7}. For one marked band \([l,r]\) at total level \(D\) put
\(L_D(v)=\log(v(D-l)/(l(D-v)))\). Its upper price divided by \(E_*\) is
\begin{equation}\label{eq:8}
 \frac a{2D}\left\{L_D(r)
   +\int_3^{(D-l)/a}\frac{\log(u-2)}{u-1}
                     L_D(\min(r,D-au))\,du\right\},
\end{equation}
omitting the integral for upper endpoint \(\le3\). Integrate \(1/[t(D-t)]\) on \([l,r]\), using the
same upper delay formula below 5 and exchanging the order on \(u\le(D-t)/a\). Formulas
\eqlink{7}--\eqlink{8} have nonnegative integrands. For \eqlink{7}, on each cell \([u_{-},u_{+}]\) take
\(\log(u_{-}-2)\), \(\log((s-1)/u_{+})\), and the denominator \(u_{+}-1\) for a lower bound.
For \eqlink{8}, use \(\log(u_{+}-2)\), the denominator \(u_{-}-1\), and
\(L_D(\min(r,D-au_{-}))\) for an upper bound. The last factor decreases with \(u\).

\subsection{Ordered triples}

For a triple write \(w\) for its largest exponent, with available true split \(v=\min(w,1-w)\). Put
\(l_*=b\) without a mark and \(l_*=a\) with one. The least exponent \(t\) has range
\[
  \max(l_*,1-2w)\ \le t\le\ \min((1-w)/2,1-w-b),
\]
intersected with \(t\le b\) in the one-mark case. The two remaining primes then obey the cutoff
\(b\), and the third exponent is \(1-w-t\). Here \(1/3\le w\le 1-b-l_*\). If \(w\le1/2\), the split
is at least \(1/3\). If \(w>1/2\), it is at least \(a+b=0.3761\). Thus every triple uses the
334-cell table, including the turning point \(w=1/2\). On a mesh cell \(w\in[l,r]\), use the least
level \(D\) in \seclink{7} over all \(v\)-cells intersecting \([\min(l,1-r),\,\min(r,1-l,1/2)]\),
with the baseline floor already included. Enlarge the \(t\)-interval by using \(1-2r\) on the left
and \(1-l\) on the right. Denote the endpoints of each nonempty interval by \(t_0,t_1\). The
integral of \(1/[wt(1-w-t)]\) is at most
\[
 \frac{r-l}{l(1-r)}
       \log\frac{t_1(1-r-t_0)}{t_0(1-r-t_1)} .
\]
Multiply by \(a/D\) without a mark or \(a/(2D)\) with a mark. The code checks \(t_1<1-r\) on every
retained cell. Each increasing ordering is counted once in the limiting mass.

\subsection{One-mark quartets}

For a quartet the unique mark \(t\in[a,1-3b]\) leaves three unordered factors of exponents at least
\(b\). If \(w\) is their largest exponent, the actual shorter split \(\{t,w\}\) against the other
two has exponent
\[
               (1+2t)/3\ \le t+w\le 1-2b=0.4352<1/2 .
\]
For mass at a fixed \(t\), define \(G_1(s)=1_{s\ge1}\) and
\(G_j(s)=\int_{j-1}^{s-1}G_{j-1}(u)du/u\), zero when the upper endpoint is too small. To derive
this, consider the ordered-coordinate integral on the \emph{full labelled} simplex of total \(y\)
and minimum \(b\), divided by \(j!\). Multiplication by \(y=\sum_i t_i\) cancels one denominator in
each of \(j\) symmetric terms. Integration over the canceled coordinate reduces the expression to
the integral of the corresponding \((j-1)\)-factor mass with total from \((j-1)b\) to \(y-b\). Thus
the unordered density at total \(y\) is \(G_j(y/b)/y\). In particular \(G_2(s)=\log(s-1)\) for
\(s\ge2\), and
\[
           G_3(3+z)=\int_0^z\frac{\log(1+y)}{2+y}\,dy .
\]
On a least-prime cell \([l,r]\), use the minimum level across the full split range
\([(1+2l)/3,\,1-2b]\). Its contribution divided by \(E_*\) is at most
\((r-l)aG_3((1-l)/b)/(2D\,l(1-r))\). For \(z=(1-l)/b-3<0.21\) a rational upper polynomial is
obtained by integrating the Taylor series of \(\log(1+y)/(2+y)\) through its positive degree-nine
term. The coefficient of \(y^i\) has absolute value \(c_i=\sum_{j=1}^i 1/(j2^{i-j+1})\) and sign
\((-1)^{i-1}\). Since \(c_{i+1}=c_i/2+1/(2(i+1))\le 3c_i/2\), the alternating terms decrease on this
domain.

\subsection{Directed evaluation}

For a reproducible directed sum, all log arguments below are rational numbers at least one. At
precision \(P=10^{32}\), the routine for \(2\operatorname{atanh}(u)\), \(0\le u\le1/3\), rounds down
the odd powers and each summand in \(P\) units. Its returned integer is a lower bound and adding 256
is an upper bound in those units. Indeed the error in the current odd power is initially \(<1\) and
its next error is at most the previous error divided by 9, plus \(1+1/3\), hence \(<3/2\). There are
at most 40 retained terms because the stored power shrinks by at least a factor of nine. Each
divided summand loses less than \(5/2\) units. After the stored power reaches zero the remaining
true tail before doubling is at most \((3/2)/(1-1/9)\). The factor 256 covers these losses after
doubling. The logarithm of \(p/q\) is reduced exactly to a multiple of \(\log 2\), a table entry
\(\log(i/256)\) with \(256\le i<512\), and a residual logarithm. Each uses
\(\log(v)=2\operatorname{atanh}((v-1)/(v+1))\). Thus its upper bound adds at most
\(256(\text{shift}+2)\) units to its lower bound.

Round every quadrature contribution in the sign needed for a lower result, in ticks of \(10^{-18}\).
Apply the common factor only \emph{after} the signed sum. For an elementary lower bound on \(E_*\),
convexity of \(1/t\) and the trapezoid inequality give \(0<H_n-\log n-\gamma<1/(2n)\) by summing
\(\log(1+1/k)-1/(k+1)\) from \(k=n\) upwards. At \(n=100\) the directed log bound yields
\(\gamma>0.5772\). The exponential series through degree eight gives \(E_*>3.562\).

The \(48\,000\) subdivisions in each delay integral, the largest-prime mesh \(1/(3\cdot10^6)\) and
the \(3\,200\) quartet cells give Table~\ref{tab:price}.

\begin{table}[htbp]
\centering
\caption{Directed endpoints in units of \(10^{-18}\), after division
by \(E_*=2e^\gamma\). The four subtractions use upper bounds for
positive magnitudes.}\label{tab:price}
\begin{tabular}{lrr}
\toprule
Contribution & Rounding & Integer endpoint\\
\midrule
Original primes & down & \(280\,270\,552\,445\,100\,329\)\\
Half the marked sum & up & \(185\,683\,050\,515\,266\,292\)\\
Triples with no mark & up & \(10\,604\,283\,153\,117\,831\)\\
Half the triples with one mark & up & \(83\,781\,401\,883\,887\,966\)\\
Half the quartets with one mark & up & \(200\,435\,492\,896\,498\)\\
\midrule
Difference & down & \(1\,381\,399\,931\,742\)\\
\bottomrule
\end{tabular}
\end{table}

Since \(3.562\times1\,381\,399\,931\,742\) rounds down to
\(4\,920\,546\,556\,865\), the limiting lower coefficient is at least
\(0.000004920546556865\). Independently rounding each of the five endpoint sums with the full
factor \(2e^\gamma\) included gives the further directed check
\[
 \begin{aligned}
10^{-18}\big(&998364301069686879-661429919522042802\\
             &-37773992472760126-298441488070868830\\
             &-713980255964370\big)=0.000004920748050751 .
\end{aligned}
\]

These bounds and the uniform model errors prove
Theorem~\ref{thm:centred}. Siegel's bound in \seclink{3} accounts for
the possible ineffectivity of its threshold. \hfill\(\square\)

\begin{remark}[Size of the margin]\label{rem:margin}
The four upper bounds in Table~\ref{tab:price} nearly exhaust the original
lower bound. Their subtraction leaves \(0.000001381399931742\) before
the common factor. With \(E_*>3.562\), the directed bound is
\(0.000004920546556865\,M_a\) at the level of the limiting coefficient.
Its surplus over the coefficient in Theorem~\ref{thm:centred} is only
\(0.000000000546556865\) in units of \(M_a\).
The smallest exponent margin in the independent distribution tests of \seclink{7} is \(0.0000155\)
before the final square root.
\end{remark}

\clearpage
\appendix
\section{Integer verification}\label{app:cert}
The two listings form a single Python~3 program. The first checks the
level on each marked band and each physical split. Its output list
\texttt{levels} passes the actual 334 levels to the second listing,
which evaluates the signed lower bound with outward rounding. To run
the program from the source of this article, use
\begin{Verbatim}[fontsize=\small]
ulimit -v 2300000
sed -n '/^# BEGIN CERTIFICATE$/,/^# END CERTIFICATE$/p' main.tex |
  nice -n 10 python3 -I -S -B -
\end{Verbatim}
The output reports \(19\,740\) certified cells and the six method minima
in \seclink{7}. The final two lines give the entries of
Table~\ref{tab:price} and the lower bound \(4\,920\,546\,556\,865\) in
units of \(10^{-18}M_a\).

\subsection{Moduli and physical splits}
\begin{Verbatim}[fontsize=\scriptsize]
# BEGIN CERTIFICATE
from collections import Counter
from itertools import product

U = 1_000_000
h, fmax, theta = 955285, 50, 455155
h0, tau = h - fmax, U - h
a, b, baseline = 93700, 282400, 471055

def mark_bands():
    thresholds = [387300, 386000, *range(383000, 340999, -3000)]
    rows = []
    for index, u in enumerate(thresholds):
        lift = 15820 if index == 0 else min((U-2*u)//14, (3*u-U)//10)-400
        rows.append((h0-U+(U-u)//2-450, h0-500000+lift, u))
    return rows

def select(v0, v1, D, mark_cap, smooth):
    j = v0-fmax-1
    anchor = D-v0+U-h0
    seeds = (anchor, (4*U-7*v0-fmax)//12, mark_cap, D-mark_cap,
             (D-2*v0+tau)//2)
    candidates = {p+e for p in seeds for e in (24,80,160,300,650,1200)}
    candidates.update(anchor+e for e in (2400,4300,7600,12500,20500,32500))
    candidates.update(D-mark_cap-e for e in (30,120,900))
    best = (-10**7, 0, '')
    for s in candidates:
        if not 0 < s < D:
            continue
        r, z = D-s, D+s+v1-h0
        common = (v0-1+h0-U-r, theta-r, j-s, h0-D-s, max(r,s)-mark_cap)
        if min(common) <= 0:
            continue
        def offer(method, *tests):
            return (min(*common, *tests), s, method)
        if smooth:
            t = 2*max(z,0)+100
            c = r+s
            best = max(best, offer('terminal-A', j-s-t, t-2*z, c-4*z,
                       2*j-c-4*z-max(0,tau+s+t-j)))
            continue
        t = 4*max(z,0)+100
        for m in (1,2):
            beta = m*s-z-100
            c = r+(2+m)*s
            for width in (0,beta):
                if width >= 0:
                    best = max(best, offer('direct'+str(m), m*s-z-width, c-4*z,
                               2*j-c-4*z-max(0,tau-width)))
            c = (2+m)*s
            best = max(best, offer('outer-A'+str(m), beta, m*s-z-beta, j-r-t,
                       t-4*z, c-8*z, 2*j-c-8*z-max(0,tau+r+t-j-beta)))
        beta, c = s-z-100, r+s
        best = max(best, offer('moving-A', beta, s-z-beta, j-2*s-t, t-4*z,
                   c-8*z, 2*j-c-8*z-max(0,tau+2*s+t-j-beta)))
    return best

def raw_margin(v0, v1, D, sigma, mode):
    rho = D-sigma
    zmax = D+sigma+v1-h0
    smooth = mode == 'terminal-A'
    direct = mode.startswith('direct')
    m = int(mode[-1]) if mode[-1].isdigit() else 1
    t = (2 if smooth else 4)*max(zmax,0)+100
    widths = [0] if smooth else [m*sigma-zmax-100]
    if direct:
        widths.append(0)
    best = -10**9
    for beta in widths:
        if beta < 0:
            continue
        least = 10**9
        for f,v,r,s in product((0,fmax),(v0,v1),(0,rho),(theta-rho,sigma)):
            j, z = v-f-1, f+r+2*s+v-h
            terms = [8*(h+v-U-f-r-1), 8*s, 8*(j-s), 8*(h-f-r-2*s)]
            if direct:
                c = r+(2+m)*s
                terms += [4*(m*s-z-beta), 2*c-8*z,
                          4*j-2*c-8*z-2*max(0,tau-beta)]
            elif smooth:
                p,c = s,r+s
                terms += [8*(j-p-t), 4*t-8*z, 2*c-8*z,
                          4*j-2*c-8*z-2*max(0,tau+p+t-j)]
            else:
                p,c = (2*s,r+s) if mode == 'moving-A' else (r,(2+m)*s)
                terms += [4*(m*s-z-beta), 8*(j-p-t), 2*t-8*z, c-8*z,
                          2*j-c-8*z-max(0,tau+p+t-j-beta)]
            least = min(least, *terms)
        best = max(best, least)
    return best

def certified_levels():
    counts = Counter()
    minimum = {}
    def verify(v,w,D,mark,smooth,record):
        margin,sigma,method = record
        assert margin >= 25 and max(sigma,D-sigma) > mark
        gain = raw_margin(v,w,D,sigma,method)
        assert gain > 0
        counts[method] += 1
        minimum[method] = min(minimum.get(method,10**9),gain)
    for mark,D,u in mark_bands():
        ranges = ((True,(U-u)//2-6,u+6),(False,u-6,U//2))
        for smooth, left, right in ranges:
            for v in range(left,right,160):
                w = min(v+160,right)
                verify(v,w,D,mark,smooth,select(v,w,D,mark,smooth))
    levels = []
    for v in range(333000,500000,500):
        w = v+500
        low, high = 0,50000
        while high-low > 50:
            trial = (low+high)//2
            D = h0-500000+trial
            if select(v,w,D,0,False)[0] >= 25:
                low = trial
            else:
                high = trial
        if low:
            D = h0-500000+low
            verify(v,w,D,0,False,select(v,w,D,0,False))
        else:
            D = theta
        levels.append(max(baseline,D))
    assert len(levels) == 334 and sum(counts.values()) == 19740
    assert min(minimum.values()) == 124
    print("cells, least eighth-millionths",sum(counts.values()),sorted(minimum.items()))
    return levels

levels = certified_levels()
# END CERTIFICATE
\end{Verbatim}

\subsection{Directed sieve coefficients}
\begin{Verbatim}[fontsize=\scriptsize]
# BEGIN CERTIFICATE
from fractions import Fraction as Q
from math import factorial

prec = 10**32
ticks = 10**18

def lower_twice_atanh(p,q):
    assert 0 <= 3*p <= q
    power = prec*p//q
    square = prec*p*p//(q*q)
    total,degree = 0,1
    while power:
        total += power//degree
        power = power*square//prec
        degree += 2
    assert degree <= 81
    return 2*total

log_two = lower_twice_atanh(1,3)
anchors = [lower_twice_atanh(i-256,i+256) for i in range(256,512)]

def log_bound(p,q,upper):
    assert p >= q > 0
    if p == q:
        return 0
    shift = p.bit_length()-q.bit_length()
    if p < q << shift:
        shift -= 1
    q <<= shift
    i = 256*p//q
    value = shift*log_two + anchors[i-256] + lower_twice_atanh(256*p-i*q,256*p+i*q)
    return value + (256*(shift+2) if upper else 0)

def logq(x,upper):
    return log_bound(x.numerator,x.denominator,upper)

def ceil_ratio(p,q):
    return -((-p)//q)

def floor_ticks(x):
    return x.numerator*ticks//x.denominator

def ceil_ticks(x):
    return ceil_ratio(x.numerator*ticks,x.denominator)

def original_price(n):
    s = Q(baseline,a)
    assert 5 < s < 6
    step = (s-4)/n
    total = 0
    for i in range(n):
        left = 3+i*step
        right = left+step
        d = right-1
        first = logq(left-2,False)
        second = logq((s-1)/right,False)
        total += first*second*d.denominator*ticks//(prec**2*d.numerator)
    return floor_ticks((Q(logq(s-1,False),prec)+step*Q(total,ticks))/s)

def mark_price(left,right,D,n):
    def ratio_log(v):
        return logq(v*(D-left)/(left*(D-v)),True)
    left,right = Q(left),Q(right)
    s = (D-left)/a
    assert 1 < (D-right)/a <= s < 5
    value = Q(ratio_log(right),prec)
    if s > 3:
        step = (s-3)/n
        total = 0
        for i in range(n):
            u = 3+i*step
            v = u+step
            end = min(right,D-a*u)
            d = u-1
            numerator = logq(v-2,True)*ratio_log(end)*d.denominator*ticks
            total += ceil_ratio(numerator,prec**2*d.numerator)
        value += step*Q(total,ticks)
    return ceil_ticks(value*a/(2*D))

def triple_price(one_mark):
    mesh,scale = 3,3*U
    aa,bb = a*mesh,b*mesh
    stop = scale-bb-(aa if one_mark else bb)
    total = 0
    for left in range(scale//3,stop):
        right = left+1
        t0 = 2*max(aa if one_mark else bb,scale-2*right)
        t1 = min(scale-left,2*(scale-left-bb),2*bb if one_mark else 2*scale)
        if t0 >= t1:
            continue
        R = 2*(scale-right)
        assert 0 < t0 < t1 < R
        v0,v1 = min(left,scale-right), min(right,scale-left,scale//2)
        i0 = (v0-333000*mesh)//(500*mesh)
        i1 = min(333,(v1-333000*mesh)//(500*mesh))
        assert 0 <= i0 <= i1
        D = min(levels[i0:i1+1])
        logarithm = log_bound(t1*(R-t0),t0*(R-t1),True)
        numerator = a*scale*logarithm*ticks
        denominator = (1+one_mark)*D*left*(scale-right)*prec
        total += ceil_ratio(numerator,denominator)
    return total

def quartet_price(n):
    coeff = [(-1)**(i-1)*sum(Q(1,j*2**(i-j+1)) for j in range(1,i+1))/(i+1)
             for i in range(1,10)]
    step = Q(U-3*b-a,n)
    total = 0
    last = (U-2*b-333000)//500
    for i in range(n):
        left = a+i*step
        right = left+step
        z = (U-left)/b-3
        assert 0 <= z < Q(21,100)
        poly = Q(0)
        for c in reversed(coeff):
            poly = c+z*poly
        upper_G = z*z*poly
        first = int(((U+2*left)/3-333000)//500)
        D = min(levels[first:last+1])
        total += ceil_ticks(step*a*U*upper_G/(2*left*(U-right)*D))
    return total

harmonic = sum(Q(1,n) for n in range(1,101))
g0 = Q(5772,10000)
assert harmonic-Q(log_bound(100,1,True),prec)-Q(1,200) > g0
assert 2*sum(g0**i/factorial(i) for i in range(9)) > Q(3562,1000)
original = original_price(48000)
marked,left = 0,a
for cap,D,_ in mark_bands():
    right = min(cap,b)
    if right > left:
        marked += mark_price(left,right,D,48000)
    if right == b:
        break
    left = right
assert right == b
zero,one,four = triple_price(0),triple_price(1),quartet_price(3200)
net = original-marked-zero-one-four
assert net > 0
lower = 3562*net//1000
print("directed ticks with common factor removed",original,marked,zero,one,four,net)
print("lower ticks after common factor",lower)
assert lower >= 4_920_000_000_000
# END CERTIFICATE
\end{Verbatim}

\pdfbookmark[1]{References}{biblio}

\end{document}